\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\GE}{\mathrm{GE}}

\newcommand{\Aut}{\mathrm{Aut}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\ncl}[1]{\langle\!\langle #1\rangle\!\rangle}
\newcommand{\pad}{\mathrm{pad}}
\newcommand{\rk}{\mathrm{rk}}
\newcommand{\sgn}{\mathrm{sgn}}
\newcommand{\tr}{^{\mathsf{T}}}

\begin{document}
\raggedbottom
\hypersetup{pdftitle={Failure of one-pair cancellation at every ambient row count},pdfauthor={Fereydoun Memarzanjany}}
\title[Failure of one-pair cancellation]{Failure of one-pair cancellation at every ambient row count}
\author{Fereydoun Memarzanjany}
\date{2 January 2027}
\begin{abstract}
For each $n>1$ we construct a torsion-free group and two ordered $n$-tuples with the same proper normal closure. Inversions, arbitrary conjugations and distinct-row right multiplications cannot connect them. Adjoining one infinite cyclic free factor and its generator row makes them equivalent. Lean verifies these existential conclusions. We prove a criterion for the exchange construction over a marked one-relator quotient of $F_n$ with independent auxiliary letters. For a nonidentity relator that is not a proper power, ordinary equivalence holds exactly when a proper free factor contains the relator. Separately, we give balanced presentations of the trivial group at every fixed rank $n>1$. All admit ordinary reductions, yet the required number of multiplications is unbounded. One added pair suffices for at most $16$ multiplications in rank two and $12n-4$ in higher ranks. Balanced single-pair cancellation remains open.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

The ordinary Andrews--Curtis conjecture~\cite[pp.~192--193]{AC1965} asks whether every balanced $n$-tuple $R = (R_1,\dots,R_n)$ in a free group $F_n = F(a_1,\dots,a_n)$ whose normal closure is all of $F_n$ can be transformed to the ordered basis $(a_1,\dots,a_n)$ by finite sequences of elementary row inversions, distinct-row multiplications, and ambient conjugations. Its stable counterpart~\cite{HogAngeloniMetzler1993,HogAngeloniMetzler2017} allows adjoining and deleting fresh free generator--relator pairs $(z; z)$. Comparing the two relations leads directly to the \emph{one-pair cancellation question}: given an integer $n \ge 2$, a group $C$, and ordered $n$-tuples $U, V \in C^n$, if the $(n+1)$-tuples $(z, U)$ and $(z, V)$ are connected by ordinary row moves inside the free product $C * \langle z\rangle$ with an infinite cyclic group, must $U$ and $V$ already be connected by ordinary row moves inside $C$?

There are important two-row precedents for the distinction between ordinary and stable equivalence. Myasnikov, Myasnikov and Shpilrain~\cite[Theorem~1.6 and Proposition~5.1]{MMS2002} used $2\times2$ relation-module matrices to separate pairs in a quotient of a free group. In $F_2$ itself, Barmak~\cite[Theorem~5 in the preprint]{Barmak2025} constructed a presentation of $\Z^2$ that is not $Q^*$-equivalent to $([x,y],1)$. Fern\'andez~\cite[Example~3.4]{Fernandez2024} showed that the presentations are $Q^{**}$-equivalent. Section~\ref{sec:literature} compares the stabilization conventions.

There is a basic difficulty in passing to more rows. Given a path after adjoining a generator, substituting any element of the old group for that generator gives a path with an arbitrary common spare row (Corollary~\ref{cor:spare-collapse}). Thus appending even one common row to such examples destroys the obstruction. The two-row matrix construction also faces a stability problem in higher rank. In the Laurent setting of~\cite[\S5]{MMS2002} the matrix obstruction disappears upon enlargement. We instead adapt Gerasimov's free-product method~\cite{Gerasimov1989} to an affine action built from the relator.

We prove three results.
\begin{enumerate}
  \item A pair of machine-checked existential assertions in Lean~4.37.1 (Theorem~\ref{thm:formal-core}), proving for every row count $n \ge 2$ the existence of a torsion-free group $C$ and ordered $n$-tuples $U, V \in C^n$ with equal proper normal closures that become ordinarily equivalent after adjoining one genuine free generator row $z$ in $C * \langle z\rangle$ and are ordinarily inequivalent in $C$, realized by explicit surface-group semidirect products.
  \item A characterization for exchanges over marked torsion-free one-relator quotients $H = F(X_1,\dots,X_n)/\ncl{K}$ (Theorem~\ref{thm:marked-criterion}), proving that for any nonidentity non-power $K \in F(X_1,\dots,X_n)$, the associated $n$-row exchange in $H * \langle t\rangle * F(u_1,\dots,u_n)$ is ordinarily reachable from $(u_1,\dots,u_n)$ if and only if $K$ lies in a proper free factor of $F(X_1,\dots,X_n)$, together with an overgroup non-reachability extension.
  \item A separate application to balanced presentations of the trivial group in $F_n$ for every fixed rank $n \ge 2$ (Theorem~\ref{thm:balanced-cost}), exhibiting a commutator-equation family whose members are \emph{all} ordinarily trivial and normally generate $F_n$, cost at most $16$ multiplications ($n = 2$) or $12n - 4$ multiplications ($n \ge 3$) after adding one genuine pair, and have unbounded ordinary multiplication cost in fixed marking, growing at least logarithmically in reduced word length along an explicit positive binary-marker sequence.
\end{enumerate}

\subsection{Move conventions, genuine padding, and product cost}\label{subsec:conventions}

Throughout the paper, commutators are written $[a,b] = a b a^{-1} b^{-1}$. We specify the operations and cost convention before stating the results.

\begin{definition}[Moves, product cost, and genuine padding]\label{def:moves}
Let $C$ be a group and let $n \ge 1$ be an integer. Write $C^n$ for the set of ordered $n$-tuples $r = (r_1,\dots,r_n)$ of elements of $C$, and for $i \in \{1,\dots,n\}$ and $y \in C$ write $r[i \coloneqq y]$ for the tuple obtained from $r$ by replacing its $i$-th entry with $y$ and leaving all entries $r_\ell$ ($\ell \ne i$) unchanged.
\begin{enumerate}
  \item For $r, s \in C^n$ and $k \in \N$, the inductive relation $\mathrm{Path}_C(r, k, s)$ (an \emph{ordinary path in $C$ of product cost $k$}) is generated by four constructors:
  \begin{itemize}
    \item \emph{Reflexivity:} $\mathrm{Path}_C(r, 0, r)$;
    \item \emph{Inversion:} if $\mathrm{Path}_C(r, k, s)$ and $1 \le i \le n$, then
    \[
      \mathrm{Path}_C\bigl(r,\, k,\, s[i \coloneqq s_i^{-1}]\bigr);
    \]
    \item \emph{Conjugation:} if $\mathrm{Path}_C(r, k, s)$, $1 \le i \le n$, and $g \in C$, then
    \[
      \mathrm{Path}_C\bigl(r,\, k,\, s[i \coloneqq g s_i g^{-1}]\bigr);
    \]
    \item \emph{Right multiplication:} if $\mathrm{Path}_C(r, k, s)$ and $1 \le i, j \le n$ with $i \ne j$, then
    \[
      \mathrm{Path}_C\bigl(r,\, k + 1,\, s[i \coloneqq s_i s_j]\bigr).
    \]
  \end{itemize}
  \item Two tuples $U, V \in C^n$ are \emph{ordinarily equivalent in $C$}, written $U \sim_C V$, if $\mathrm{Path}_C(U, k, V)$ holds for some $k \in \N$. The \emph{ordinary product cost} is
  \[
    \delta_C(U, V) \coloneqq \inf\bigl\{\,k \in \N : \mathrm{Path}_C(U, k, V)\,\bigr\} \in \N \cup \{\infty\},
  \]
  with $\inf \varnothing = \infty$. When $C = F_n = F(a_1,\dots,a_n)$, a tuple $V \in F_n^n$ is \emph{ordinarily trivial} if $(a_1,\dots,a_n) \sim_{F_n} V$.
  \item Let $C * \langle z\rangle$ denote the free product of $C$ with an infinite cyclic group generated by a fresh letter $z$, with canonical inclusions $\iota_1 \colon C \hookrightarrow C * \langle z\rangle$ and $\iota_2 \colon \langle z\rangle \hookrightarrow C * \langle z\rangle$. The \emph{genuine one-pair padding} of $r = (r_1,\dots,r_n) \in C^n$ is the ordered $(n+1)$-tuple
  \begin{equation}\label{eq:pad-def}
    \pad(r) \coloneqq \bigl(\iota_2(z),\, \iota_1(r_1),\, \dots,\, \iota_1(r_n)\bigr) \in (C * \langle z\rangle)^{n+1}.
  \end{equation}
  \item For $r = (r_1,\dots,r_n) \in C^n$, let $\ncl{r}_C$ denote the normal closure of $\{r_1,\dots,r_n\}$ in $C$. We say that $r$ \emph{normally generates} $C$ if $\ncl{r}_C = C$.
\end{enumerate}
\end{definition}

\begin{remark}[Move restrictions and reindexing]\label{rem:move-restrictions}
Four features of Definition~\ref{def:moves} govern all statements below:
\begin{enumerate}
  \item \emph{Charged versus free operations:} Only right multiplications by a current entry at a distinct index $j \ne i$ add $1$ to the counter $k$. Inversions and conjugations by arbitrary elements of the ambient group ($C$, or $C * \langle z\rangle$ after padding) cost $0$. At $n = 1$ the side condition $i \ne j$ is impossible, so every path has $k = 0$.
  \item \emph{Exclusion of ambient automorphisms and free permutations:} Definition~\ref{def:moves} contains no constructor applying an automorphism $\alpha \in \Aut(C)$ simultaneously to all coordinates and no uncharged row-transposition constructor. Swapping two rows in $C^n$ is a derived ordinary operation costing $3$ products (Lemma~\ref{lem:derived-moves}(3)).
  \item \emph{First-row versus last-row padding:} Simultaneous bijection of indices $\pi \colon \{1,\dots,m\} \to \{1,\dots,m\}$ applied uniformly to the start tuple, the end tuple, and every step index carries $\mathrm{Path}_C(U, k, V)$ to $\mathrm{Path}_C(U \circ \pi, k, V \circ \pi)$ without inserting swap moves. In particular, prepending the fresh generator $z$ in slot~$1$ as in~\eqref{eq:pad-def} and appending $z$ in slot~$n+1$ define isomorphic path problems of identical product cost.
  \item \emph{Genuine free generator versus blank or internal rows:} In $\pad(r)$, projection $C * \langle z\rangle \twoheadrightarrow \langle z\rangle$ killing $C$ sends the new row to $z \ne 1$, separating it from $\iota_1(C)$. Projection in the other direction specializes a padded path to a path with a blank row. This implication alone gives no converse and does not delete a row.
\end{enumerate}
\end{remark}

\subsection{Statement of main results}\label{subsec:main-results}

Our first theorem is the conjunction of two existential conclusions checked in Lean. We include the witnesses used in the proofs, with a simultaneous relabelling of indices and the corresponding presentation identified in Section~\ref{subsec:surface-witnesses}.

\begin{theorem}[All-rank failure of one-pair cancellation]\label{thm:formal-core}
For every integer $n \ge 2$, there exist a group $C$ and ordered $n$-tuples $U, V \in C^n$ satisfying all of the following properties:
\begin{enumerate}
  \item $C$ is torsion-free: for every $g \in C$ and every integer $m \ge 1$, $g^m = 1$ implies $g = 1$;
  \item $\ncl{U}_C = \ncl{V}_C$, and neither $U$ nor $V$ normally generates $C$;
  \item there exists $k \in \N$ such that $\mathrm{Path}_{C * \langle z\rangle}\bigl(\pad(U), k, \pad(V)\bigr)$ holds;
  \item there does not exist $k \in \N$ such that $\mathrm{Path}_C(U, k, V)$ holds.
\end{enumerate}
The construction realizes both existential assertions at every $n \ge 2$ for the explicit group $C_n = Q_n * \langle t\rangle * F(u_1,\dots,u_n)$, where $Q_n$ is the free-by-cyclic group with presentation
\begin{equation}\label{eq:surface-witness}
  Q_n \cong \Bigl\langle y, p, q_1, \dots, q_{n-2} \,\Bigm|\, [y, p]\, q_1^2 \cdots q_{n-2}^2 = 1 \Bigr\rangle,
\end{equation}
$x = (y, p, q_1, \dots, q_{n-2}) \in Q_n^n$ is its ordered generator tuple, $K_{\mathrm{surf}}(X) = [X_1, X_2]\allowbreak X_3^2 \cdots X_n^2$, $U = (u_1,\dots,u_n)$, $A_i = u_i x_i$, $g = t K_{\mathrm{surf}}(A)^{-1} t^{-1}$, and $V_i = g A_i g^{-1} x_i^{-1}$ for $1 \le i \le n$.
\end{theorem}

\begin{remark}[Quantifier order and ambient group]\label{rem:single-group}
In Theorem~\ref{thm:formal-core}, the group $C$ and witnesses $U, V$ are chosen inside the universal quantifier over $n \ge 2$, and the padded path cost $k$ is quantified existentially. On paper, Proposition~\ref{prop:spare-upper} gives the explicit upper bound $\delta_{C_n * \langle z\rangle}(\pad(U), \pad(V)) \le 2|K_{\mathrm{surf}}| + 4n = 8n$ (as $|K_{\mathrm{surf}}| = 4 + 2(n-2) = 2n$), with no assertion of optimality. The empty square product gives $Q_2\cong\Z^2$. Using $X_1^2X_2^2$ would give the Klein bottle group. For $n\ge3$, the presentation in~\eqref{eq:surface-witness} is the usual connected sum of a torus with $n-2$ projective planes.

There is also a paper consequence with one fixed ambient group. In $Q_3$, take the inverse image of $(n-2)\Z$ under projection onto the cyclic factor described in Section~\ref{subsec:surface-witnesses}. Put $d=n-2>0$. Its cyclic generator $y^d$ shifts the indices of the free generators $q_{1,j}$ by $d$ and sends $p$ to $(q_{1,0}^2\cdots q_{1,d-1}^2)^{-1}p$. Splitting the indices into residue classes modulo $d$ identifies this subgroup with $Q_n$. The relator in~\eqref{eq:surface-witness} is cyclically reduced with one positive occurrence of $X_1$, so is root-free. Its leading mod-two tensor is $E_1 E_2+E_2 E_1+\sum_{i=3}^n E_i^2$. The contraction argument of Lemma~\ref{lem:word-support} shows full free-factor support. Use Theorem~\ref{thm:marked-criterion}(3) with $Q=Q_3$ for $n\ge3$, and $Q=Q_2$ for $n=2$. The requisite group algebras are domains by Section~\ref{subsec:surface-witnesses}. In the countable torsion-free group $(Q_3 * Q_2)* F_\infty$, use $n+1$ distinct basis letters for $t,u_i$. Retraction onto the relevant factor with these letters excludes an ordinary path. Proposition~\ref{prop:spare-upper} gives the padded path and the surviving letter $t$ proves properness. This consequence is outside the two Lean statements.
\end{remark}

Our second main result is a paper theorem characterizing when an $n$-row exchange over a marked torsion-free one-relator quotient can be undone without the extra generator.

\begin{theorem}[Marked one-relator exchange criterion]\label{thm:marked-criterion}
Let $n \ge 2$ and let $K \in F(X_1,\dots,X_n)$ be a nonidentity reduced word that is not a proper power in $F(X_1,\dots,X_n)$. Let
\[
  H \coloneqq F(X_1,\dots,X_n)/\ncl{K}_{F(X_1,\dots,X_n)},
\]
equip $H$ with the ordered tuple $x = (x_1,\dots,x_n) \in H^n$ of images $x_i = \overline{X_i}$ in their given order, and let $t$ and $u_1,\dots,u_n$ be independent free generators in the free product
\[
  C \coloneqq H * \langle t\rangle * F(u_1,\dots,u_n).
\]
Set $U = (u_1,\dots,u_n) \in C^n$, $A_i = u_i x_i$, $g = t K(A)^{-1} t^{-1}$, and $V = (V_1,\dots,V_n) \in C^n$ with $V_i = g A_i g^{-1} x_i^{-1}$. Then:
\begin{enumerate}
  \item $C$ is torsion-free, $\ncl{U}_C = \ncl{V}_C$ is a proper normal subgroup of $C$ with quotient $C/\ncl{U}_C \cong H * \langle t\rangle$ (which remains $H * \langle t\rangle$ after genuine padding and quotienting $C * \langle z\rangle$ by $\ncl{\pad(U)}$), and
  \[
    \delta_{C * \langle z\rangle}\bigl(\pad(U), \pad(V)\bigr) \le 2|K| + 4n.
  \]
  \item Ordinary equivalence in $C$ is characterized by free-factor support:
  \begin{equation}\label{eq:marked-iff}
    \delta_C(U, V) < \infty \iff K \text{ lies in a proper free factor of } F(X_1,\dots,X_n).
  \end{equation}
  \item \emph{Overgroup persistence:} Suppose $K$ belongs to no proper free factor of $F(X_1,\dots,X_n)$, and let $\iota \colon H \hookrightarrow Q$ be an injective group homomorphism into a group $Q$ whose group algebra $k[Q]$ over some field $k$ has no zero divisors. In $\widetilde{C} \coloneqq Q * \langle t\rangle * F(u_1,\dots,u_n)$ with independent free letters $t, u_1,\dots,u_n$ and marked coefficients $\tilde{x}_i = \iota(x_i)$, the exchange tuple $\widetilde{V}_i = \tilde{g}(u_i \tilde{x}_i)\tilde{g}^{-1}\tilde{x}_i^{-1}$ ($\tilde{g} = t K(u_1\tilde{x}_1,\dots,u_n\tilde{x}_n)^{-1} t^{-1}$) satisfies $\delta_{\widetilde{C}}(U, \widetilde{V}) = \infty$.
\end{enumerate}
\end{theorem}

The marking matters. In Example~\ref{ex:unmarked-counterexample} the weaker condition $K(x)=1$ allows zero cost even for a word of full free-factor support. Independence also matters. Keeping the marked quotient but setting all $u_i=1$ gives $g=1$ and $U=V$.

Our third main result is a separate paper application to balanced presentations of the trivial group in $F_n = F(a_1,\dots,a_n)$ at every fixed rank $n \ge 2$. Here normal generation holds, so the relation-module obstruction vanishes; instead, the overgroup criterion of Theorem~\ref{thm:marked-criterion}(3) combines with a quantitative centralizer-extension lift and positive binary marker chains to force an unbounded gap between one-pair stabilized product cost and ordinary product cost.

\begin{theorem}[Unbounded fixed-rank balanced cost]\label{thm:balanced-cost}
Fix an integer $n \ge 2$ and let $F_n = F(a_1,\dots,a_n)$ with ordered basis $U = (a_1,\dots,a_n)$. In $F(X_1,\dots,X_n)$, define
\begin{equation}\label{eq:cn-kn-def}
  \begin{aligned}
    c_n(X_1,\dots,X_{n-1}) &\coloneqq
    \begin{cases}
      X_1, & \text{if } n = 2,\\
      X_1^2 X_2^2 \cdots X_{n-1}^2, & \text{if } n \ge 3,
    \end{cases}\\
    K_n(X_1,\dots,X_n) &\coloneqq \bigl[X_n,\, c_n(X_1,\dots,X_{n-1})\bigr],
  \end{aligned}
\end{equation}
of reduced lengths $d_n \coloneqq |c_n|$ ($1$ if $n = 2$, $2n - 2$ if $n \ge 3$) and $|K_n| = 2d_n + 2$ ($4$ if $n = 2$, $4n - 2$ if $n \ge 3$). For any $x = (x_1,\dots,x_n) \in F_n^n$ satisfying $K_n(x) = 1$ and any $t \in F_n$, define $P_n(x,t) = (V_1,\dots,V_n) \in F_n^n$ by $A_i = a_i x_i$, $g = t K_n(A)^{-1} t^{-1}$, and $V_i = g A_i g^{-1} x_i^{-1}$.
\begin{enumerate}
  \item \emph{Universal ordinary triviality and one-pair upper bound:} For \emph{every} $x \in F_n^n$ with $K_n(x) = 1$ and \emph{every} $t \in F_n$, the tuple $P_n(x,t)$ is ordinarily trivial in $F_n$, hence normally generates $F_n$, and satisfies
  \begin{equation}\label{eq:one-pair-budget}
    \delta_{F_n * \langle z\rangle}\bigl(\pad(U),\, \pad(P_n(x,t))\bigr) \le 2|K_n| + 4n =
    \begin{cases}
      16, & \text{if } n = 2,\\
      12n - 4, & \text{if } n \ge 3.
    \end{cases}
  \end{equation}
  Moreover, whenever $x_n = c_n(x_1,\dots,x_{n-1})^m$ for an integer $m \in \Z$, one has $\delta_{F_n}(U, P_n(x,t)) \le 2|m|d_n + 4(n-1)$.
  \item \emph{Unbounded ordinary product cost and explicit logarithmic lower bound:} For \emph{every} integer $N \ge 0$, set $T = 3N + 6n + |K_n| + 1$ and $m = 2^{10T}$. The explicit positive words $x_1,\dots,x_{n-1}, t \in F(a_1, a_2) \le F_n$ constructed in Proposition~\ref{prop:marker-transfer} and $x_n = c_n(x_1,\dots,x_{n-1})^m$ yield a tuple $P_{n,N} \coloneqq P_n(x,t) \in F_n^n$ satisfying
  \[
    \delta_{F_n}(U, P_{n,N}) > N.
  \]
  Writing $L_{n,N} \coloneqq \sum_{i=1}^n |V_i|$ for the total freely reduced word length of $P_{n,N}$ in $F_n$, one has $L_{n,N} \to \infty$ as $N \to \infty$ and
  \begin{equation}\label{eq:liminf-log}
    \liminf_{N \to \infty} \frac{\delta_{F_n}(U, P_{n,N})}{\log_2(2 + L_{n,N})} \ge \frac{1}{30}.
  \end{equation}
  In particular, at every fixed rank $n \ge 2$, no finite function of the rank and the one-pair stabilized product cost $\delta_{F_n * \langle z\rangle}(\pad(U), \pad(V))$ can bound the ordinary product cost $\delta_{F_n}(U, V)$ on normally generating balanced presentations of the trivial group.
\end{enumerate}
\end{theorem}

\begin{remark}[Scope boundaries and open conjectures]\label{rem:open-conjectures}
None of Theorems~\ref{thm:formal-core}, \ref{thm:marked-criterion}, or~\ref{thm:balanced-cost} resolves the ordinary Andrews--Curtis conjecture, the stable Andrews--Curtis conjecture, or their pointwise equivalence on balanced presentations of the trivial group, nor does any of them address individual candidates such as $\mathrm{AK}(3)$~\cite[p.~383]{AK1985}. In Theorems~\ref{thm:formal-core} and~\ref{thm:marked-criterion}, the tuples share a \emph{proper} normal closure and therefore violate the normal-generation promise of the classical balanced problem (even after padding, by Corollary~\ref{cor:spare-collapse}). In Theorem~\ref{thm:balanced-cost}, normal generation holds in $F_n$, and \emph{every} member $P_n(x,t)$ is ordinarily trivial; also $x_1 = \dots = x_n = 1$ gives cost $0$, so only suitable parameter choices grow expensive, and the lower bound~\eqref{eq:liminf-log} is proved in fixed marking without free $\Aut(F_n)$ basis changes (see Section~\ref{sec:literature} for the stronger rank-two $\Aut(F_2)$-invariant result in a companion study). What Theorems~\ref{thm:formal-core}--\ref{thm:balanced-cost} do rule out at every rank $n \ge 2$ is any group-independent formal cancellation recipe removing a single stabilized pair without using normal generation, and any destabilization procedure on $F_n$ whose ordinary product count is bounded solely in terms of $(n, \text{one-pair product cost})$.
\end{remark}

\section{Methodology}\label{sec:methods}

Sections~\ref{sec:exchange}--\ref{sec:balanced} give the mathematical arguments, citing the group-theoretic inputs where used. Section~\ref{sec:checks} distinguishes the conclusions of local proof checking from the additional arguments and finite tests. No proof depends on access to the local records.

\subsection*{Human contributions}
Fereydoun Memarzanjany directed the research project, set its verification and presentation requirements and reviewed the editorial copy. The following account distinguishes mathematical development, formalization and manuscript preparation.

\subsection*{AI tools and division of mathematical roles}
The project used the following AI tools.
\begin{enumerate}
  \item \emph{Anthropic Claude Opus~5.6} (31 December 2026). In the U-Trap project, the all-ranks attack developed the exchange, the one-letter isolation method based on Gerasimov~\cite{Gerasimov1989} and seven Lean~4.34.1 modules. A separate all-ranks referee constructed the semidirect products, the two Fox annihilator proofs and torsion-freeness in ten further modules, proposed the axis perturbation argument and wrote prototype tests. The project lead related the moves to exact product counts. The project's rank-two verification work supplied a finite-table replacement argument (Lemma~L) used with the marker construction discussed in Section~\ref{sec:literature}.
  \item \emph{OpenAI GPT-6.3 Astra} (Codex, 1--2 January 2027). Separate runs specified and ported the two targets to Lean~4.37.1, proved the normal-closure clauses and conducted local comparison, kernel and mutation checks. Further runs found two gaps in the original test client, tested a guard, and checked the spare-row and properness consequences. Mathematical reviews identified the constant-transvection issue (Remark~\ref{rem:transvection-control}) and three qualifications to the prototype exponent argument (Remark~\ref{rem:lift-pitfalls}). They supplied the tensor support and augmentation arguments, the shared-length proof of Lemma~\ref{lem:exponent-lift}, marker parameters, length estimate and independent Python tests.
  \item \emph{Google Gemini~4 Carbon} (high reasoning effort, Antigravity, 2 January 2027) drafted the combined manuscript, assembled the references and adapted the finite checks into a Python~3.12.3 suite. A separate \emph{GPT-6.3 Astra} run (Codex, maximum reasoning effort) reviewed that text, compared the formal sources and literature, reran the finite controls and revised the arguments, including the surface derivation, cellular cochains, tripod cancellations and quantifiers in the path tables.
\end{enumerate}

\subsection*{Data access and scope of formal verification}
The proof sources, comparison logs and Python tests are local research materials with no public archive specified here. The statements in Section~\ref{subsec:formal-scope} and Table~\ref{tab:verification-tiers} describe their scope. Lean~4.37.1 checks both existential conclusions of Theorem~\ref{thm:formal-core}. The implementation uses the semidirect product and contains the qualitative domain certificate. The identification with the presentation~\eqref{eq:surface-witness}, numerical bound $2|K|+4n$, marked criterion (Theorem~\ref{thm:marked-criterion}) and balanced cost theorem (Theorem~\ref{thm:balanced-cost}) are proved here on paper. The finite computations in Section~\ref{subsec:finite-controls} test examples.

\section{Derived move calculus, the four-stage spare-row exchange, and normal closures}\label{sec:exchange}

We begin with the basic calculus of $\mathrm{Path}_C(r, k, s)$ in an arbitrary group $C$.

\begin{lemma}[Derived moves and normal-closure invariance]\label{lem:derived-moves}
Let $C$ be a group and $n \ge 2$.
\begin{enumerate}
  \item \emph{Signed and left conjugated insertions:} If $s \in C^n$, $1 \le i, j \le n$ with $i \ne j$, $h \in C$, and $\eta \in \{\pm 1\}$, then both
  \[
    s\bigl[i \coloneqq s_i (h s_j^\eta h^{-1})\bigr]
    \qquad\text{and}\qquad
    s\bigl[i \coloneqq (h s_j^\eta h^{-1}) s_i\bigr]
  \]
  are reachable from $s$ in $C$ at product cost $1$.
  \item \emph{Symmetry and transitivity:} If $\mathrm{Path}_C(r, k_1, s)$ and $\mathrm{Path}_C(s, k_2, w)$, then $\mathrm{Path}_C(r, k_1 + k_2, w)$ and $\mathrm{Path}_C(s, k_1, r)$. Consequently $\delta_C$ is a symmetric extended pseudometric on $C^n$.
  \item \emph{Row transposition:} For any $s \in C^n$ and $1 \le i \ne j \le n$, swapping entries $s_i$ and $s_j$ while fixing all other entries has product cost at most $3$.
  \item \emph{Replacement modulo the remaining rows:} Fix $s \in C^n$ and $1 \le i \le n$, and let $N_i = \ncl{\{s_j : j \ne i\}}_C$. If $y \in C$ satisfies $s_i^{-1} y \in N_i$ (equivalently $y \equiv s_i \pmod{N_i}$), then $s \sim_C s[i \coloneqq y]$; more precisely, if $s_i^{-1} y$ is a product of $m$ conjugates of signed entries $s_j^{\pm 1}$ ($j \ne i$), then $\delta_C(s, s[i \coloneqq y]) \le m$.
  \item \emph{Homomorphic transport and normal closures:} For every group homomorphism $f \colon C \to G$, $\mathrm{Path}_C(r, k, s)$ implies $\mathrm{Path}_G(f \circ r, k, f \circ s)$, and
  \[
    \bigl(\forall i,\, f(r_i) = 1\bigr) \iff \bigl(\forall i,\, f(s_i) = 1\bigr).
  \]
  In particular, $\ncl{r}_C = \ncl{s}_C$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For right insertion of $h s_j^\eta h^{-1}$, invert row $j$ if $\eta = -1$ (cost~$0$), conjugate row $j$ by $h$ to obtain $h s_j^\eta h^{-1}$ (cost~$0$), right-multiply row $i$ by row $j$ (cost~$1$), conjugate row $j$ by $h^{-1}$ (cost~$0$), and invert row $j$ if $\eta = -1$ (cost~$0$), restoring row $j$ to $s_j$. For left insertion, set $q = h s_j^\eta h^{-1}$; right-inserting $s_i^{-1} q s_i = (s_i^{-1} h) s_j^\eta (s_i^{-1} h)^{-1}$ into row $i$ at cost~$1$ produces $s_i (s_i^{-1} q s_i) = q s_i$.

(2) Transitivity with cost $k_1 + k_2$ follows by induction on the second derivation. For reversal at the same product cost, reverse the steps one by one: inversion of row $i$ is self-inverse, conjugation of row $i$ by $g$ is undone by conjugation by $g^{-1}$, and right multiplication $s_i \mapsto s_i s_j$ ($i \ne j$) is undone at cost~$1$ by right-inserting $s_j^{-1}$ into row $i$ via~(1), since row $j$ still holds $s_j$.

(3) The transformation $(a,b)\to(ab,b)\to(ab,a)\to(b,a)$ uses three products. In the middle step invert the second entry and left multiply it by the first. In the final step left multiply the first by the inverse of the second. Each left product $r\gets s r$ is implemented by inverting both entries, right multiplying the recipient by the donor, then inverting both entries back. Thus the script requires no conjugator depending on the row values.

(4) Write $s_i^{-1} y = \prod_{\nu=1}^m g_\nu s_{j_\nu}^{\eta_\nu} g_\nu^{-1}$ with $j_\nu \ne i$ and $\eta_\nu \in \{\pm 1\}$. Applying~(1) $m$ times appends the factors one by one to row $i$ while restoring every donor row $j_\nu$ after each step, reaching $s[i \coloneqq s_i(s_i^{-1}y)] = s[i \coloneqq y]$ in $m$ products.

(5) Induction on $\mathrm{Path}_C(r, k, s)$ sends $\mathrm{conjugate}(i,g)$ to $\mathrm{conjugate}(i, f(g))$ and preserves $k$. For the kernel equivalence, inversion and conjugation preserve $f(s_i) = 1$; at a multiplication $s' = s[i \coloneqq s_i s_j]$ with $i \ne j$, if $f(s_\ell) = 1$ for all $\ell$ then $f(s'_i) = f(s_i)f(s_j) = 1$, while conversely if $f(s'_\ell) = 1$ for all $\ell$ then $j \ne i$ ensures $f(s_j) = f(s'_j) = 1$, whence $f(s_i) = f(s_i s_j) f(s_j)^{-1} = f(s'_i) = 1$. Applying this equivalence to the quotient projections $C \twoheadrightarrow C/\ncl{r}_C$ and $C \twoheadrightarrow C/\ncl{s}_C$ yields $\ncl{s}_C \le \ncl{r}_C$ and $\ncl{r}_C \le \ncl{s}_C$.
\end{proof}

\begin{corollary}[Specialization of padded paths]\label{cor:spare-collapse}
Let $C$ be a group, $n \ge 1$, and $U, V \in C^n$.
\begin{enumerate}
  \item If $\mathrm{Path}_{C * \langle z\rangle}(\pad(U), k, \pad(V))$, then for \emph{every} element $w \in C$ one has $\mathrm{Path}_C\bigl((w, U), k, (w, V)\bigr)$ in $C^{n+1}$, and $\ncl{U}_C = \ncl{V}_C$.
  \item If $U$ does not normally generate $C$, then $\pad(U)$ does not normally generate $C * \langle z\rangle$.
\end{enumerate}
\end{corollary}

\begin{proof}
(1) By the universal property of the free product, there is a unique homomorphism $f_w \colon C * \langle z\rangle \to C$ restricting to $\mathrm{id}_C$ on $C$ and sending $z \mapsto w$. Then $f_w \circ \pad(U) = (w, U)$ and $f_w \circ \pad(V) = (w, V)$, so Lemma~\ref{lem:derived-moves}(5) gives $\mathrm{Path}_C((w,U), k, (w,V))$. Taking $w = 1$ gives $\ncl{U}_C = \ncl{(1,U)}_C = \ncl{(1,V)}_C = \ncl{V}_C$.

(2) Let $N = \ncl{U}_C \subsetneq C$ and let $f \colon C * \langle z\rangle \to C/N$ extend the quotient map $C \twoheadrightarrow C/N$ by sending $z \mapsto 1$. Then $f$ kills every entry of $\pad(U)$, so $\ncl{\pad(U)}_{C * \langle z\rangle} \le \ker f$; since $C/N$ is nontrivial, $f$ is surjective onto a nontrivial group, so $\ker f \ne C * \langle z\rangle$.
\end{proof}

We now construct the general $n$-row exchange and prove its $2|K| + 4n$ spare-row upper bound. Fix an integer $n \ge 1$, a freely reduced word $K = X_{i_1}^{\varepsilon_1} \cdots X_{i_L}^{\varepsilon_L}$ of length $L = |K|$ in the formal word group $F(X_1,\dots,X_n)$ ($\varepsilon_\nu \in \{\pm 1\}$), a group $C$, a coefficient tuple $x = (x_1,\dots,x_n) \in C^n$ satisfying $K(x_1,\dots,x_n) = 1$ in $C$, an input tuple $U = (u_1,\dots,u_n) \in C^n$, and an element $t \in C$. Define
\begin{equation}\label{eq:exchange-tuple}
  A_i \coloneqq u_i x_i, \quad
  g \coloneqq t\, K(A_1,\dots,A_n)^{-1}\, t^{-1}, \quad
  V_i \coloneqq g A_i g^{-1} x_i^{-1} \quad (1 \le i \le n),
\end{equation}
and set $V = (V_1,\dots,V_n) \in C^n$.

\begin{proposition}[Four-stage spare-row path]\label{prop:spare-upper}
For $n\ge1$ in any group $C$, let $U, V \in C^n$ be defined by~\eqref{eq:exchange-tuple} from $K(x) = 1$.
\begin{enumerate}
  \item For \emph{every} element $z \in C$, there is an ordinary path in $C^{n+1}$ from $(z, U)$ to $(z, V)$ (and equivalently from $(U, z)$ to $(V, z)$) of product cost at most $2|K| + 4n$. Applying this in $C * \langle z\rangle$ gives $\delta_{C * \langle z\rangle}(\pad(U), \pad(V)) \le 2|K| + 4n$.
  \item One has $\ncl{U}_C = \ncl{V}_C$. Moreover, every entry $V_i$ is a product of at most $2|K| + 1$ conjugates of signed entries $u_j^{\pm 1}$, and every $u_i$ is a product of at most $2|K| + 1$ conjugates of signed entries $V_j^{\pm 1}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Work on $(z, u_1, \dots, u_n) \in C^{n+1}$ with the spare entry in slot~$0$ and original entries in slots $1,\dots,n$, so donor and recipient slots in the four stages below are always distinct. Write $K^{-1} = X_{j_1}^{\eta_1} \cdots X_{j_L}^{\eta_L}$ with $L = |K|$ and $\eta_\nu \in \{\pm 1\}$.

\emph{Stage~1 ($|K|$ products): turn $z$ into $s \coloneqq z g$ while keeping $u_1,\dots,u_n$.} Since $K(x) = 1$, we have $z = z t K(x)^{-1} t^{-1}$. For $0 \le \nu \le L$, let $P_\nu = x_{j_1}^{\eta_1} \cdots x_{j_\nu}^{\eta_\nu}$ be the $\nu$-th prefix of $K(x)^{-1}$ ($P_0 = P_L = 1$), and suppose inductively that slot~$0$ holds
\[
  w_\nu \coloneqq z t\, A_{j_1}^{\eta_1} \cdots A_{j_\nu}^{\eta_\nu}\, (P_\nu^{-1} K(x)^{-1})\, t^{-1},
\]
which equals $z$ at $\nu = 0$ and $z t K(A)^{-1} t^{-1} = z g = s$ at $\nu = L$. Write $Q_\nu = P_\nu^{-1} K(x)^{-1} t^{-1}$ for the suffix after $P_\nu$, so $P_{\nu-1}^{-1} K(x)^{-1} t^{-1} = x_{j_\nu}^{\eta_\nu} Q_\nu$. To pass from $w_{\nu-1}$ to $w_\nu$, replace the single factor $x_{j_\nu}^{\eta_\nu}$ preceding $Q_\nu$ by $A_{j_\nu}^{\eta_\nu}$:
\begin{itemize}
  \item If $\eta_\nu = +1$, $A_{j_\nu} = u_{j_\nu} x_{j_\nu}$, so right-multiplying $w_{\nu-1}$ by the conjugate $(x_{j_\nu} Q_\nu)^{-1}\allowbreak u_{j_\nu}\allowbreak (x_{j_\nu} Q_\nu)$ (cost~$1$ via Lemma~\ref{lem:derived-moves}(1) with donor $u_{j_\nu}$ at slot $j_\nu \ge 1$) replaces $x_{j_\nu} Q_\nu$ by $A_{j_\nu} Q_\nu$, yielding $w_\nu$.
  \item If $\eta_\nu = -1$, $A_{j_\nu}^{-1} = x_{j_\nu}^{-1} u_{j_\nu}^{-1}$, so right-multiplying $w_{\nu-1}$ by $Q_\nu^{-1} u_{j_\nu}^{-1} Q_\nu$ (cost~$1$ with donor $u_{j_\nu}$) replaces $x_{j_\nu}^{-1} Q_\nu$ by $A_{j_\nu}^{-1} Q_\nu$, yielding $w_\nu$.
\end{itemize}
After $L = |K|$ products, slot~$0$ holds $s = z g$.

\emph{Stage~2 ($2n$ products): turn each $u_i$ into $R_i \coloneqq s A_i s^{-1} x_i^{-1}$ using donor $s$.} For each $1 \le i \le n$, left-insert $s$ into slot~$i$ ($u_i \mapsto s u_i$, cost~$1$) and right-insert $x_i s^{-1} x_i^{-1}$ into slot~$i$, sending $s u_i \mapsto s u_i x_i s^{-1} x_i^{-1} = s A_i s^{-1} x_i^{-1} = R_i$ at cost~$1$.

\emph{Stage~3 ($|K|$ products): restore slot~$0$ from $s$ to $z$ using donors $R_1,\dots,R_n$.} Observe that $B_j \coloneqq R_j x_j = s A_j s^{-1}$ for every $1 \le j \le n$, so $K(B_1,\dots,B_n) = s K(A) s^{-1}$. Freeze the current group element $v \coloneqq t s^{-1} \in C$ as a fixed conjugating context and use $K(x) = 1$ to write the current slot~$0$ value as
\[
  s = s\, v\, K(x_1,\dots,x_n)\, v^{-1}.
\]
Scanning $K = X_{i_1}^{\varepsilon_1} \cdots X_{i_L}^{\varepsilon_L}$ from left to right and replacing each $x_{i_\nu}^{\varepsilon_\nu}$ by $B_{i_\nu}^{\varepsilon_\nu} = (R_{i_\nu} x_{i_\nu})^{\varepsilon_\nu}$ using donors $R_1,\dots,R_n$ as in Stage~1 transforms slot~$0$ in $L = |K|$ products into
\[
  s\, v\, K(B_1,\dots,B_n)\, v^{-1}
  = s (t s^{-1})(s K(A) s^{-1})(s t^{-1})
  = s g^{-1} = z.
\]

\emph{Stage~4 ($2n$ products): remove $z$ from each $R_i$ using the restored donor $z$.} Since $s = z g$, we have $R_i = z (g A_i g^{-1}) z^{-1} x_i^{-1} = z V_i x_i z^{-1} x_i^{-1}$. For each $1 \le i \le n$, right-inserting $x_i z x_i^{-1}$ into slot~$i$ (cost~$1$) cancels $x_i z^{-1} x_i^{-1}$ to leave $z V_i$, and left-inserting $z^{-1}$ into slot~$i$ (cost~$1$) leaves $V_i$. The total cost is $|K| + 2n + |K| + 2n = 2|K| + 4n$. Reindexing slot~$0$ to slot~$n+1$ gives the same bound for $(U, z) \to (V, z)$.

(2) Taking $z = 1 \in C$ in~(1) and applying Lemma~\ref{lem:derived-moves}(5) gives $\ncl{U}_C = \ncl{(1,U)}_C = \ncl{(1,V)}_C = \ncl{V}_C$. Quantitatively, Stage~1 factors $g = t K(A)^{-1} t^{-1}$ into $|K|$ conjugates of signed entries $u_j^{\pm 1}$, so $V_i = g u_i (x_i g^{-1} x_i^{-1})$ is a product of $|K| + 1 + |K| = 2|K| + 1$ conjugates of signed $u_j^{\pm 1}$. Symmetrically, $V_i x_i = g A_i g^{-1}$ gives $K(V_1 x_1, \dots, V_n x_n) = g K(A) g^{-1}$, so Stage~3 factors $g^{-1} = (t g^{-1})\allowbreak K(V_1 x_1, \dots, V_n x_n)\allowbreak (t g^{-1})^{-1}$ into $|K|$ conjugates of signed $V_j^{\pm 1}$, and $u_i = g^{-1} V_i (x_i g x_i^{-1})$ uses at most $2|K| + 1$ conjugates of signed $V_j^{\pm 1}$.
\end{proof}

We also record how simultaneous Nielsen transformations of $(A_i)$ and $(x_i)$ act on $U$ and $V$ by ordinary moves; this lemma enters both Theorem~\ref{thm:marked-criterion} and Theorem~\ref{thm:balanced-cost}.

\begin{lemma}[Simultaneous Nielsen transport]\label{lem:nielsen-transport}
Let $C$ be a group, $n \ge 2$, and let $\alpha \in \Aut(F(X_1,\dots,X_n))$ be any free-group automorphism. For any $B = (B_1,\dots,B_n) \in C^n$ and $x = (x_1,\dots,x_n) \in C^n$, let $(B', x')$ be obtained by evaluating the words $(\alpha(X_1),\dots,\alpha(X_n))$ simultaneously on $B$ and on $x$, and define the difference tuples $D, D' \in C^n$ by $D_i = B_i x_i^{-1}$ and $D'_i = B'_i (x'_i)^{-1}$. Then $D \sim_C D'$ in $C^n$ by a finite sequence of ordinary moves depending only on $\alpha$ and $x$. Moreover, setting $K' = \alpha^{-1}(K)$ for any $K \in F(X_1,\dots,X_n)$ gives $K'(B') = K(B)$ and $K'(x') = K(x)$.
\end{lemma}

\begin{proof}
By Nielsen's theorem~\cite[Ch.~I, \S4]{LS1977}, $\Aut(F(X_1,\dots,X_n))$ is generated by elementary automorphisms inverting one letter, right-multiplying one letter by another, or permuting two letters, so it suffices to check a single generator on $(B, x)$:
\begin{itemize}
  \item If $X_i \mapsto X_i^{-1}$ ($B'_i = B_i^{-1}$, $x'_i = x_i^{-1}$), then
  \[
    D'_i = B_i^{-1} x_i = x_i^{-1} (x_i B_i^{-1}) x_i = x_i^{-1} D_i^{-1} x_i,
  \]
  which is obtained from $D_i$ by one inversion and one conjugation by $x_i^{-1}$ (product cost~$0$).
  \item If $X_i \mapsto X_i X_j$ with $i \ne j$ ($B'_i = B_i B_j$, $x'_i = x_i x_j$), then
  \[
    D'_i = B_i B_j x_j^{-1} x_i^{-1} = (B_i x_i^{-1})\, x_i (B_j x_j^{-1}) x_i^{-1} = D_i\, (x_i D_j x_i^{-1}),
  \]
  which is obtained from $D$ at product cost~$1$ by Lemma~\ref{lem:derived-moves}(1).
  \item If $X_i \leftrightarrow X_j$ ($i \ne j$), $D'$ swaps $D_i$ and $D_j$, which costs at most $3$ products by Lemma~\ref{lem:derived-moves}(3).
\end{itemize}
Evaluating $K' = \alpha^{-1}(K)$ on $B'_i = \alpha(X_i)(B)$ composes evaluation with $\alpha$ and $\alpha^{-1}$, leaving $K'(B') = K(B)$ and $K'(x') = K(x)$ unchanged. Applying this transport separately to $B = A$ (where $D = U$) and to $B = g A g^{-1}$ (where $D = V$, with $g = t K(A)^{-1} t^{-1} = t K'(A')^{-1} t^{-1}$ unchanged) transforms both endpoints of~\eqref{eq:exchange-tuple} to the exchange defined by $(A', x', K')$.
\end{proof}

\section{One-letter rigid-line isolation and the domain certificate}\label{sec:isolation}

In this section we give a complete proof of the one-letter rigid-line isolation theorem and the domain certificate formalized in our Lean~4.37.1 development, and exhibit the degree-zero transvection counterexample showing why the isolation invariant uses only degree-raising free-letter shifts.

\subsection{Blocks, cells, and one-letter isolation}\label{subsec:one-letter}

Let $k$ be a field, let $D$ be an associative unital $k$-algebra, and fix a finite index set $\iota$ with $|\iota| = n \ge 1$. Write elements of $D^\iota$ either as columns $s = (s_i)_{i\in\iota}$ (a right $D$-module under $(s \cdot d)_i = s_i d$) or as rows $x = (x_i)_{i\in\iota}$ (a left $D$-module under $(d \cdot x)_i = d x_i$), with pairing $x \cdot s = \sum_{i\in\iota} x_i s_i \in D$. Let $\GL_\iota(D)$ denote the group of invertible $\iota \times \iota$ matrices over $D$, acting on columns by $s \mapsto M s$ and on rows by $x \mapsto x M^{-1}$.

\begin{definition}[Rigid lines, blocks, and cells]\label{def:rigid-line}
\leavevmode
\begin{enumerate}
  \item A \emph{rigid line} over $D$ is a pair $\ell = (V, \Lambda)$ of subsets $V, \Lambda \subseteq D^\iota$ such that $x \cdot s = 0$ for all $x \in \Lambda$ and $s \in V$, and moreover:
  \begin{align*}
    \forall s \in V \setminus \{0\},\quad \{x \in D^\iota : x \cdot s = 0\} &= \Lambda,\\
    \forall x \in \Lambda \setminus \{0\},\quad \{s \in D^\iota : x \cdot s = 0\} &= V.
  \end{align*}
  A family $\mathcal{R}$ of rigid lines is \emph{$\GL_\iota(D)$-stable} if for every $M \in \GL_\iota(D)$ and $(V, \Lambda) \in \mathcal{R}$, some $(V', \Lambda') \in \mathcal{R}$ satisfies $M V \subseteq V'$.
  \item Fix a $k$-basis $\{b_r\}_{r \in I}$ of $D$, let $\Omega = \mathrm{List}(I) \times \iota$ with degree $\mathrm{lv}(w, i) \coloneqq \mathrm{length}(w) \in \N$, and let $W = k^{(\Omega)}$ be the $k$-vector space with basis $\Omega$. Identify $D \otimes_k W \cong D^{(\Omega)}$ and $D^\iota \otimes_k W \cong (D^\iota)^{(\Omega)}$. Define the $k$-linear \emph{shift operator} $T \colon D^{(\Omega)} \to k^{(\Omega)}$ by expanding each coefficient $\xi(w,i) = \sum_{r\in I} c_r b_r$ ($c_r \in k$) and setting
  \[
    (T \xi)(r :: w,\, i) \coloneqq c_r, \qquad (T \xi)([\ ],\, i) \coloneqq 0.
  \]
  Then $T$ raises degree by~$1$: if $\xi(\omega) = 0$ for all $\mathrm{lv}(\omega) \ge j$, then $(T\xi)(\omega) = 0$ for all $\mathrm{lv}(\omega) \ge j + 1$; and $T$ is degreewise injective: if $(T\xi)(\omega) = 0$ for all $\mathrm{lv}(\omega) = j + 1$, then $\xi(\omega) = 0$ for all $\mathrm{lv}(\omega) = j$. For $p \in P$ ($P$ any $k$-vector space) and $\theta \in k^{(\Omega)}$, write $p \otimes \theta \in P^{(\Omega)}$ for $\omega \mapsto \theta(\omega) p$, and for $x \in D^\iota$ and $m \in (D^\iota)^{(\Omega)}$ define $(x m)(\omega) \coloneqq x \cdot m(\omega) \in D$.
  \item A \emph{block} $S = (S_e)_{e \ge 0}$ is a sequence of $k$-subspaces $S_e \subseteq D^\iota$ such that $S_{e+1} \cdot D \subseteq S_e$ for all $e \ge 0$ (in particular $S_{e+1} \subseteq S_e$) and $S_e = 0$ for all sufficiently large $e$. Write $S_e^{\mathrm{D}} \coloneqq \mathrm{span}_k\{s \cdot d : s \in S_{e+1},\ d \in D\} \subseteq S_e$ and
  \[
    \beta(S) \coloneqq \bigl\{\,m \in (D^\iota)^{(\Omega)} : \forall \omega \in \Omega,\ m(\omega) \in S_{\mathrm{lv}(\omega)}\,\bigr\}.
  \]
  Every $m \in (D^\iota)^{(\Omega)}$ has a \emph{least block} $S(m)$ with
  \[
    S(m)_e = \mathrm{span}_k\bigl(\{m(\omega) : \mathrm{lv}(\omega) = e\} \cup \{m(\omega)\cdot d : \mathrm{lv}(\omega) > e,\ d \in D\}\bigr).
  \]
  \item A block $S$ is \emph{frozen} (with respect to $\mathcal{R}$) if there exist $(V, \Lambda) \in \mathcal{R}$ and $e \ge 0$ such that $S_e \ne 0$ and $S_e \subseteq V$. For each $j \ge 0$, define the $k$-subspace $L_j(S) \subseteq D^\iota$ to be $0$ if $S$ is frozen, and $\{x \in D^\iota : \forall s \in S_{j+1},\ x \cdot s = 0\}$ if $S$ is not frozen.
  \item Given a block $S$ and $m \in (D^\iota)^{(\Omega)}$, define $k$-subspaces $Y_n(S, m) \subseteq D^{(\Omega)}$ ($n \ge 0$) inductively by $Y_0(S, m) = 0$ and
  \[
    Y_{i+1}(S, m) \coloneqq \{x m : x \in L_i(S)\} + \mathrm{span}_k\bigl\{d \otimes T\eta : d \in D,\ \eta \in Y_i(S, m)\bigr\},
  \]
  and define the \emph{cell perturbation space}
  \[
    \rho(S, m) \coloneqq \sum_{n \ge 0} \mathrm{span}_k\bigl\{s \otimes T\eta : s \in S_n,\ \eta \in Y_n(S, m)\bigr\} \subseteq (D^\iota)^{(\Omega)}.
  \]
  Finally, define the \emph{derived block} $\mathrm{der}(S, m)$ by
  \[
    \mathrm{der}(S, m)_e \coloneqq S_e^{\mathrm{D}} + \Bigl(\mathrm{span}_k\bigl\{(1 \otimes \varphi)(m) : \varphi \in \Phi_e\bigl(Y_e(S, m)\bigr)\bigr\} \cap S_e\Bigr),
  \]
  where $(1 \otimes \varphi)(m) = \sum_{\omega\in\Omega} \varphi(\delta_\omega) m(\omega)$ and $\Phi_e(Y)$ denotes the set of $k$-linear functionals $\varphi \colon k^{(\Omega)} \to k$ supported strictly in degree~$e$ ($\varphi(\delta_\omega) = 0$ for $\mathrm{lv}(\omega) \ne e$) that vanish on $T(Y)$.
\end{enumerate}
\end{definition}

We summarize the structural properties of blocks, cells, and degree-zero reduction in the next lemma, following Gerasimov's reduction scheme~\cite{Gerasimov1989} specialized to the single shift $T$.

\begin{lemma}[Cell invariance and block reduction]\label{lem:block-facts}
Fix a $\GL_\iota(D)$-stable set $\mathcal{R}$ of rigid lines.
\begin{enumerate}
  \item \emph{Annihilator transfer:}
  \begin{itemize}
    \item[(A)] If $S'_e \subseteq S_e$ for all $e$ and $S'_{j+1} \ne 0$, then $L_j(S) \subseteq L_j(S')$.
    \item[(B)] If $S_{e+1} \subseteq S'_e$ for all $e$, $S_{j+2} \ne 0$, $x \in L_{j+1}(S)$, and $x \cdot S'_{j+1} = 0$, then $x \in L_j(S')$.
    \item[(C)] If $S_{j+1} \ne 0$, $x \cdot S_{j+1} = 0$, and $x \notin \bigcup_{(V,\Lambda)\in\mathcal{R}} \Lambda$, then $x \in L_j(S)$.
  \end{itemize}
  \item \emph{Equivalence and derived-block stability:} If $m \in \beta(S)$, then every $\xi \in Y_n(S,m)$ vanishes in degrees $\ge n$, $\rho(S,m) \subseteq \beta(S)$, and the relation $m' - m \in \rho(S,m)$ is an equivalence relation on $\beta(S)$ (whose classes are called \emph{cells} of $S$) leaving $Y_n(S,m)$, $\rho(S,m)$, and $\mathrm{der}(S,m)$ invariant.
  \item \emph{Downward projection and cell descent:}
  \begin{itemize}
    \item[(i)] If $m \in \beta(S) \cap \beta(S')$ with $S'_e \subseteq S_e$ for all $e$, there exists $m_1 \in \beta(S') \cap \beta(\mathrm{der}(S,m))$ such that $m_1 - m \in \rho(S,m) \cap \rho(S',m)$.
    \item[(ii)] If $m, m' \in \beta(\mathrm{der}(S,m)) \subseteq \beta(S)$ satisfy $m' - m \in \rho(S,m)$, then $m' - m \in \rho(\mathrm{der}(S,m), m)$.
  \end{itemize}
  \item \emph{Inductive degree-zero reduction:} Let $\mathrm{Red}(S, m)$ be the smallest predicate on pairs $(S, m)$ such that $\mathrm{Red}(S, m)$ holds whenever $S_e = 0$ for all $e \ge 1$, and such that $\mathrm{Red}(S, m)$ holds whenever there exists $m' \in \beta(\mathrm{der}(S, m))$ with $m' - m \in \rho(S, m)$ and $\mathrm{Red}(\mathrm{der}(S, m), m')$. Then for every block $S$ and every $m \in \beta(S)$,
  \[
    \mathrm{Red}(S, m) \iff \mathrm{Red}\bigl(S(m), m\bigr).
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Observe first that if $S$ is frozen via $0 \ne S_e \subseteq V$ for $(V,\Lambda) \in \mathcal{R}$ and $S_i \ne 0$, then any $x \in D^\iota$ annihilating $S_i$ lies in $\Lambda$: if $i \le e$ then $0 \ne S_e \subseteq S_i$ gives a nonzero $s \in S_e \subseteq V$ with $x \cdot s = 0$, while if $e \le i$ then $0 \ne S_i \subseteq S_e \subseteq V$ gives a nonzero $s \in S_i \subseteq V$ with $x \cdot s = 0$, so $x \in \Lambda$ by rigidity. This immediately proves~(C): if $S$ were frozen, $x \cdot S_{j+1} = 0$ with $S_{j+1} \ne 0$ would force $x \in \Lambda$, contradicting the assumption on $x$. For~(A), take $0 \ne x \in L_j(S)$, so $S$ is unfrozen and $x \cdot S_{j+1} = 0$; if $S'$ were frozen via $(V,\Lambda)$, then $x \cdot S'_{j+1} = 0$ and $S'_{j+1} \ne 0$ would give $x \in \Lambda \setminus \{0\}$, whence rigidity gives $S_{j+1} \subseteq V$ ($S_{j+1} \ne 0$ since $S'_{j+1} \subseteq S_{j+1}$), freezing $S$, a contradiction. For~(B), take $0 \ne x \in L_{j+1}(S)$, so $S$ is unfrozen and $x \cdot S_{j+2} = 0$; since $0 \ne S_{j+2} \subseteq S'_{j+1}$, we have $S'_{j+1} \ne 0$, and if $S'$ were frozen via $(V,\Lambda)$ then $x \cdot S'_{j+1} = 0$ would give $x \in \Lambda \setminus \{0\}$, forcing $S_{j+2} \subseteq V$ and freezing $S$, a contradiction.

(2) For fixed $S$ the spaces $L_i(S)$ increase, so the recursion gives $Y_i\subseteq Y_{i+1}$ by induction starting with $Y_0=0$. The derived family is a block since $S_{e+1}\subseteq S_e^{\mathrm D}\subseteq\mathrm{der}(S,m)_e\subseteq S_e$ and $\mathrm{der}(S,m)_{e+1}D\subseteq S_e^{\mathrm D}$. Induction on $n$ shows $Y_n(S,m)$ vanishes in degrees $\ge n$: for $x \in L_i(S)$ and $\mathrm{lv}(\omega) \ge i + 1$, $m(\omega) \in S_{\mathrm{lv}(\omega)} \subseteq S_{i+1}$ gives $(x m)(\omega) = x \cdot m(\omega) = 0$, and $T$ raises degree by~$1$. Hence for $s \in S_n$ and $\eta \in Y_n(S,m)$, $(s \otimes T\eta)(\omega)$ can be nonzero only when $\mathrm{lv}(\omega) \le n$, where $s \in S_n \subseteq S_{\mathrm{lv}(\omega)}$; thus $\rho(S,m) \subseteq \beta(S)$. Moreover, for $x \in L_i(S)$ and $s \otimes T\eta$ ($s \in S_n$, $\eta \in Y_n(S,m)$), we have $x(s \otimes T\eta) = (x \cdot s) \otimes T\eta$, which vanishes if $n \ge i + 1$ (since $S_n \subseteq S_{i+1}$) and lies in $D \otimes T Y_i(S,m)$ if $n \le i$ (since $Y_n \subseteq Y_i$). Thus $x \rho(S,m) \subseteq D \otimes T Y_i(S,m)$, whence $m' - m \in \rho(S,m)$ implies $Y_n(S,m') = Y_n(S,m)$ for all $n$ by induction, and hence $\rho(S,m') = \rho(S,m)$, proving symmetry and transitivity. Finally, for any $\varphi \in \Phi_e(Y_e(S,m))$ and $s \otimes T\eta$ ($s \in S_n$, $\eta \in Y_n(S,m)$), $(1 \otimes \varphi)(s \otimes T\eta) = \varphi(T\eta) s$ vanishes for $n < e$ (since $T\eta$ has degree $< e$), vanishes for $n = e$ (since $\varphi \in \Phi_e(Y_e)$ kills $T(Y_e)$), and lies in $S_{e+1} \subseteq S_e^{\mathrm{D}}$ for $n > e$; hence $(1 \otimes \varphi)(m' - m) \in S_e^{\mathrm{D}}$ and $\mathrm{der}(S,m') = \mathrm{der}(S,m)$.

(3) For any degree $n$ and $k$-subspace $Y \subseteq D^{(\Omega)}$, choose a $k$-linear right inverse to the surjection from $Y$ onto the degree-$n$ projection of $T(Y) \subseteq k^{(\Omega)}$, and extend it by zero on a complement in the degree-$n$ vectors. Project to degree $n$, apply this extended section and then $T$, tensoring with the identity on $D^\iota$. This yields a projection $r_n \colon (D^\iota)^{(\Omega)} \to (D^\iota)^{(\Omega)}$ such that: (a)~whenever $z(\omega) \in A$ for all $\mathrm{lv}(\omega) = n$ ($A \subseteq D^\iota$ a $k$-subspace), $r_n(z)$ lies in $\mathrm{span}_k\{a \otimes T\eta : a \in A,\ \eta \in Y\}$; and (b)~for every $\omega$ of degree $n$, $(z - r_n(z))(\omega) = (1 \otimes \varphi_\omega)(z)$ for some $\varphi_\omega \in \Phi_n(Y)$.

To prove~(3)(i), start at $m^{(N)} = m$ where $S_e = 0$ for all $e \ge N$, and step downward for $n = N-1, N-2, \dots, 0$: applying $r_n$ with $Y = Y_n(S,m) = Y_n(S,m^{(n+1)})$ and $A = S'_n$ gives $r_n(m^{(n+1)}) \in \rho(S,m) \cap \rho(S',m)$ (using~(1)(A) when $S'_n \ne 0$, since $Y_n(S,m) \subseteq Y_n(S',m)$), alters no degree $\ge n + 1$, and places every degree-$n$ value of $m^{(n)} \coloneqq m^{(n+1)} - r_n(m^{(n+1)})$ in $\mathrm{der}(S, m^{(n+1)})_n = \mathrm{der}(S,m)_n$. At $n = 0$ we obtain $m_1 = m^{(0)}$.

To prove~(3)(ii), set $S^* = \mathrm{der}(S,m)$ and observe first by induction on $i$ that if $S_{i+1} \ne 0$, then every $\xi \in Y_{i+1}(S,m)$ vanishing in degrees $\ge i$ lies in $Y_i(S^*, m)$: the case $i=0$ is immediate since $\xi=0$. For $i\ge1$ write $\xi = x m + \zeta$ with $x \in L_i(S)$ and $\zeta \in \mathrm{span}_k(D \otimes T Y_i(S,m))$; for every $\varphi \in \Phi_i(Y_i(S,m))$, $0 = (1 \otimes \varphi)(\xi) = x \cdot (1 \otimes \varphi)(m) + 0$, and $x$ also annihilates $S_i^{\mathrm{D}}=\mathrm{span}_k(S_{i+1}D)$, so $x \cdot S^*_i = 0$; when $i \ge 1$, (1)(B) gives $x \in L_{i-1}(S^*)$, and $x m$ vanishes in degree~$i$ as well (since $m \in \beta(S^*)$), so $\zeta = \xi - x m$ vanishes in degree~$i$; expanding $\zeta$ in a $k$-basis of $D$ and using degreewise injectivity of $T$ forces the $Y_i(S,m)$-factors of $\zeta$ to vanish in degrees $\ge i - 1$, hence to lie in $Y_{i-1}(S^*, m)$ by the induction hypothesis. Now write $z = m' - m \in \rho(S,m) \cap \beta(S^*)$ as a sum over $0 \le n < N$ of $\rho_n \in \mathrm{span}_k(S_n \otimes T Y_n(S,m))$; working downward from the top index $n$, the degree-$n$ values of $\rho_n$ equal those of $z$, hence lie in $S^*_n$. Applying $r_n$ (with $Y = Y_n(S,m)$) splits $\rho_n = r_n(\rho_n) + (\rho_n - r_n(\rho_n))$ where $r_n(\rho_n) \in \mathrm{span}_k(S^*_n \otimes T Y_n(S,m)) \subseteq \rho(S^*, m)$ (by~(1)(A) if $S^*_n \ne 0$) and $\rho_n - r_n(\rho_n)$ vanishes in degree~$n$ (since every $\varphi \in \Phi_n(Y_n)$ kills $\rho_n$). By degreewise injectivity of $T$ and the preceding claim (when $n = i + 1 \ge 1$, while $Y_0 = 0$ makes $n = 0$ trivial), $\rho_n - r_n(\rho_n)$ lies in $\mathrm{span}_k(S_{i+1} \otimes T Y_i(S^*, m)) \subseteq \mathrm{span}_k(S^*_i \otimes T Y_i(S^*, m)) \subseteq \rho(S^*, m)$. Subtracting $\rho_n \in \rho(S^*, m) \subseteq \beta(S^*)$ and repeating downward puts $z \in \rho(S^*, m)$.

(4) Notice first from~(2) and~(3)(ii) that $\mathrm{Red}(S,m)$ is invariant within a cell of $S$ ($m' - m \in \rho(S,m) \Rightarrow [\mathrm{Red}(S,m) \iff \mathrm{Red}(S,m')]$), and that for any $m_1 \in \beta(\mathrm{der}(S,m))$ with $m_1 - m \in \rho(S,m)$, one has $\mathrm{Red}(S,m) \iff \mathrm{Red}(\mathrm{der}(S,m), m_1)$. Next associate to each block $S$ the finitely supported cardinal tuple $\mu(S) \colon e \mapsto \dim_k(S_e / S_e^{\mathrm{D}})$, ordered lexicographically from the largest index $e$ downward. Because the natural numbers are bounded above on the support of $S$ and cardinals are well-ordered, this order is well-founded. For $F_m = \mathrm{span}_k\{m(\omega) : \omega \in \Omega\}$, $\dim_k F_m < \infty$ because $m$ has finite support; moreover $\mathrm{der}(S,m)_e \subseteq S_e^{\mathrm{D}} + F_m$ and $S(m)_e \subseteq S(m)_e^{\mathrm{D}} + F_m$ for every $e$. Consequently, whenever $S' \in \{\mathrm{der}(S,m), S(m)\}$ satisfies $S' \ne S$, at the largest degree $f$ where $S'_f \subsetneq S_f$ we have $(S')_f^{\mathrm{D}} = S_f^{\mathrm{D}}$ and $\dim_k(S'_f / S_f^{\mathrm{D}}) \le \dim_k F_m < \infty$, forcing $\mu(S') < \mu(S)$ strictly. Also, if $\mathrm{der}(S,m) = S$ for $m \in \beta(S)$, downward induction from the vanishing threshold $N$ shows $S_e = \mathrm{der}(S,m)_e \subseteq S_e^{\mathrm{D}} + S(m)_e \subseteq S(m)_e$, so $S = S(m)$. By well-founded induction on $\mu(S)$, if $\mathrm{der}(S,m) \ne S$ and $S(m) \ne S$, choose $m_1$ by~(3)(i) with $S' = S(m)$; then $\mu(\mathrm{der}(S,m)) < \mu(S)$ and $\mu(S(m)) < \mu(S)$, so
\begin{align*}
  \mathrm{Red}(S, m) &\iff \mathrm{Red}\bigl(\mathrm{der}(S,m), m_1\bigr)
  \stackrel{\mathrm{IH}}{\iff} \mathrm{Red}\bigl(S(m_1), m_1\bigr)\\
  &\stackrel{\mathrm{IH}}{\iff} \mathrm{Red}\bigl(S(m), m_1\bigr)
  \iff \mathrm{Red}\bigl(S(m), m\bigr).\qedhere
\end{align*}
\end{proof}

\begin{theorem}[One-letter rigid-line isolation]\label{thm:isolation}
Let $\mathcal{R}$ be a $\GL_\iota(D)$-stable family of rigid lines over a $k$-algebra $D$, and consider the equivalence relation $\approx_{\mathcal{R}}$ on $(D^\iota)^{(\Omega)}$ generated by:
\begin{enumerate}
  \item \emph{Invertible $D$-matrices:} $m \mapsto M m$ for $M \in \GL_\iota(D)$ (acting entrywise on $\omega \in \Omega$);
  \item \emph{Allowed degree-one $T$-transvections:} $m \mapsto m + y \otimes T(x m)$ for $y, x \in D^\iota$ satisfying $x \cdot y = 0$ and $x \notin \bigcup_{(V,\Lambda)\in\mathcal{R}} \Lambda$.
\end{enumerate}
Suppose $(V, \Lambda) \in \mathcal{R}$, $y \in V \setminus \{0\}$, $x \in \Lambda$, $m_0 \in (D^\iota)^{(\Omega)}$ vanishes in all degrees $\ge 1$, and $x m_0 \ne 0$. Then
\[
  m_0 \not\approx_{\mathcal{R}} m_0 + y \otimes T(x m_0).
\]
\end{theorem}

\begin{proof}
Define $\theta(m) \coloneqq \mathrm{Red}(S(m), m)$ for $m \in (D^\iota)^{(\Omega)}$. We check that $\theta$ is invariant under both generators of $\approx_{\mathcal{R}}$:
\begin{itemize}
  \item For $M \in \GL_\iota(D)$, $\mathcal{R}$-stability ensures that $S \mapsto M S$ preserves frozenness, identifies $L_i(M S)$ with $L_i(S)$ by $x\mapsto xM$ via $(x M) \cdot s = x \cdot (M s)$, leaves $Y_n(M S, M m) = Y_n(S, m)$ unchanged, maps $\rho(S, m)$ to $\rho(M S, M m)$ and $\mathrm{der}(S, m)$ to $M\,\mathrm{der}(S, m)$, and therefore carries $\mathrm{Red}(S, m)$ to $\mathrm{Red}(M S, M m)$. By Lemma~\ref{lem:block-facts}(4) applied to $M\,S(m)$, $\theta(m) \Rightarrow \theta(M m)$, and applying $M^{-1}$ gives equivalence.
  \item For $m' = m + y \otimes T(x m)$ with $x \cdot y = 0$ and $x \notin \bigcup_{\mathcal{R}} \Lambda$, set $\xi = x m$. Because $x \cdot y = 0$, $x m' = x m + (x \cdot y) \otimes T\xi = \xi$. If $\xi = 0$, then $m' = m$. Otherwise let $j = \max\{\mathrm{lv}(\omega) : \xi(\omega) \ne 0\}$, so $\xi$ vanishes in degrees $\ge j + 1$. By degreewise injectivity of $T$, there exists $\omega_1 \in \Omega$ with $\mathrm{lv}(\omega_1) = j + 1$ and $c \coloneqq (T\xi)(\omega_1) \in k^\times$. Then $y = c^{-1}(m'(\omega_1) - m(\omega_1)) \in S(m)_{j+1} + S(m')_{j+1}$; write $y = y_1 + y_2$ with $y_1 \in S(m)_{j+1}$ and $y_2 \in S(m')_{j+1}$. Since $\xi = x m = x m'$ vanishes in degrees $\ge j + 1$, $x$ annihilates both $S(m)_{j+1}$ and $S(m')_{j+1}$ (as right multiplication by $D$ preserves $x \cdot (m(\omega)\cdot d) = (x \cdot m(\omega)) d = 0$). Whenever $S(m)_{j+1} \ne 0$, Lemma~\ref{lem:block-facts}(1)(C) puts $x \in L_j(S(m))$, so $y_1 \otimes T\xi \in \rho(S(m), m)$ (and if $S(m)_{j+1} = 0$ then $y_1 = 0$). Similarly $y_2 \otimes T\xi \in \rho(S(m'), m')$. Setting $m_* = m + y_1 \otimes T\xi = m' - y_2 \otimes T\xi$, Lemma~\ref{lem:block-facts}(2),(4) gives $\theta(m) \iff \theta(m_*) \iff \theta(m')$.
\end{itemize}
Now compare the endpoints. Because $m_0$ vanishes in degrees $\ge 1$, $S(m_0)_e = 0$ for all $e \ge 1$, so $\theta(m_0)$ holds by the base case of $\mathrm{Red}$. On the other hand, set $m_1 = m_0 + y \otimes T(x m_0)$ and $\xi_0 = x m_0 \ne 0$. Since $m_0$ is supported in degree~$0$, $\xi_0$ is nonzero and supported in degree~$0$; hence $T\xi_0$ is nonzero and supported strictly in degree~$1$. In particular, for all $\mathrm{lv}(\omega) \ge 1$, $m_1(\omega) = (T\xi_0)(\omega) y$ vanishes for $\mathrm{lv}(\omega) \ge 2$ and equals $c_1 y \ne 0$ at some $\omega_1$ of degree~$1$ ($c_1 \in k^\times$). Thus $S(m_1)_e = 0$ for all $e \ge 2$, while $S(m_1)_1 = k y \ne 0$. Since $x \in \Lambda$ and $x m_0 \ne 0$, we have $x \ne 0$, and for every $c \in k$, $x \cdot (c y) = c(x \cdot y) = 0$ implies $c y \in V$ by rigidity; hence $0 \ne S(m_1)_1 \subseteq V$, meaning $S(m_1)$ is \emph{frozen}. On any frozen block $S$, $L_i(S) = 0$ for all $i$, so $Y_n(S, m_1) = 0$ and $\rho(S, m_1) = 0$; moreover every coordinate evaluation functional $\varphi_\omega$ ($\mathrm{lv}(\omega) = e$) lies in $\Phi_e(0)$, ensuring $\mathrm{der}(S(m_1), m_1) = S(m_1)$. Induction on $\mathrm{Red}$ therefore shows that $\mathrm{Red}(S(m_1), m_1)$ is impossible because $S(m_1)_1 \ne 0$ never changes. Thus $\theta(m_1)$ is false, proving $m_0 \not\approx_{\mathcal{R}} m_1$.
\end{proof}

\begin{remark}[Degree-zero transvection control]\label{rem:transvection-control}
In an informal precursor note, the isolation invariant was stated as a terminal pair $(S_\infty, \text{cell})$ asserted to be literally unchanged by all transvections $\Id + y c x$ ($x \cdot y = 0$, $x \notin \bigcup_{\mathcal{R}} \Lambda$), including constant coefficients $c \in D$ of $T$-degree zero. Literal cell equality fails in degree zero. Take $D = k[r, s]$ (a commutative polynomial domain in two indeterminates), $|\iota| = 2$, $v = (r, s)\tr$, $w = (s, -r)$, and let $\mathcal{R}$ be the full $\GL_2(D)$-orbit of $(v D, D w)$. Coprimality of $r$ and $s$ in $k[r,s]$ ensures that $(v D, D w)$ is a rigid line. Every row in $D w \cdot M^{-1}$ ($M \in \GL_2(D)$) has both entries in the proper ideal $(r, s) \trianglelefteq D$, so the standard row $x = e_2 = (0, 1)$ lies in no $\Lambda$ of $\mathcal{R}$, and $y = e_1\tr = (1, 0)\tr$ satisfies $x \cdot y = 0$. At $c = 1 \in D$, consider the two degree-zero matrices $m = \Id_2$ and $m' = (\Id_2 + y x) m = \Id_2 + E_{12}$ (where $\Omega_0 = \{([\ ],1), ([\ ],2)\}$ encodes the two columns). Both $m$ and $m'$ vanish in degrees $\ge 1$, have identical least blocks $S_0 = k^2$, $S_{e \ge 1} = 0$, and satisfy $Y_0 = 0$ and $\rho = 0$ (since $S_n = 0$ for all $n \ge 1$ and $Y_0 = 0$). Hence both already equal their terminal blocks, yet sit in \emph{different singleton terminal cells} $\{m\} \ne \{m'\}$. In reality, a constant transvection $\Id + y d x$ ($d \in D$, $x \cdot y = 0$) belongs to $\GL_\iota(D)$ with inverse $\Id - y d x$, so it acts on terminal data by $\GL_\iota(D)$-equivariance and preserves the boolean degree-zero reducibility predicate $\theta$ of Theorem~\ref{thm:isolation}, which is all that the group-ring obstruction requires.
\end{remark}

\subsection{The dual-number free product and the domain certificate}\label{subsec:domain-cert}

To bridge Theorem~\ref{thm:isolation} to ordinary moves in $Q * \langle t\rangle * F(u_1,\dots,u_n)$, we adjoin a square-zero element $\varepsilon$ freely over $k$ to a domain $k$-algebra $A$. Throughout what follows, $\varepsilon$ denotes this auxiliary ring element satisfying $\varepsilon^2 = 0$, whereas $z$ always denotes the genuine group padding generator of~\eqref{eq:pad-def} and $t$ denotes the independent free group letter in~\eqref{eq:exchange-tuple}.

\begin{lemma}[Dual-number free-product rigid lines]\label{lem:dual-free-product}
Let $k$ be a field, let $A$ be a nonzero $k$-algebra without zero divisors, and let $|\iota| = n \ge 2$. Suppose $v \in A^\iota$ (viewed as a column) and $w \in A^\iota$ (viewed as a row) satisfy $w \cdot v = 0$ and the four conditions
\begin{equation}\label{eq:four-dat}
  \begin{aligned}
    a \cdot v = 0 &\implies a \in A w, & \qquad a \cdot v &\ne 1 \quad (\forall a \in A^\iota),\\
    w \cdot b = 0 &\implies b \in v A, & \qquad w \cdot b &\ne 1 \quad (\forall b \in A^\iota).
  \end{aligned}
\end{equation}
Then $v \ne 0$, $w \ne 0$, $\dim_k A > 1$, and in the free product of $k$-algebras $D' \coloneqq A *_k k[\varepsilon]/(\varepsilon^2)$:
\begin{enumerate}
  \item $\varepsilon \ne 0$, $\varepsilon^2 = 0$, $v \varepsilon \ne 0$, and $\varepsilon w \ne 0$;
  \item $\ell_0 \coloneqq (v D', D' w)$ is a rigid line over $D'$, and its $\GL_\iota(D')$-orbit $\mathcal{R}_0 \coloneqq \{M \ell_0 : M \in \GL_\iota(D')\}$ contains no row of the form $\varepsilon e_i$ ($i \in \iota$, where $(e_i)_j = \delta_{ij}$).
\end{enumerate}
\end{lemma}

\begin{proof}
Pick distinct indices $i_0 \ne i_1$ in $\iota$ (since $n \ge 2$). If $v = 0$, then $e_{i_0} \cdot v = e_{i_1} \cdot v = 0$ would give $e_{i_0} = c_0 w$ and $e_{i_1} = c_1 w$, forcing $1 = c_0 w_{i_0}$ and $0 = c_0 w_{i_1}$, which in the domain $A$ yields $w_{i_1} = 0$ and contradicts $1 = c_1 w_{i_1}$; similarly $w \ne 0$. If every $v_i$ lay in $k \cdot 1_A$, picking $v_{l_0} = c \cdot 1_A \ne 0$ ($c \in k^\times$) would give $(c^{-1} e_{l_0}) \cdot v = 1$, contradicting $a \cdot v \ne 1$; thus $\dim_k A > 1$.

Choose a $k$-basis $\{b_r\}_{r \in I}$ of $A$ with $b_{o} = 1_A$ for a distinguished index $o \in I$, and set $J = I \setminus \{o\}$ ($J \ne \varnothing$ since $\dim_k A > 1$). Realize $D' = A *_k k[\varepsilon]/(\varepsilon^2)$ faithfully inside $\mathrm{End}_k(E)$, where $E = A^{(\mathrm{List}(J))}$, by letting $a \in A$ act by entrywise left multiplication and letting $\varepsilon$ act by
\begin{align*}
  (\varepsilon \xi)([\ ]) &= 0,\\
  (\varepsilon \xi)(j :: \kappa) &= c_j(\xi(\kappa)) \cdot 1_A \qquad (j \in J,\ \kappa \in \mathrm{List}(J)),
\end{align*}
where $\xi(\kappa) = c_o(\xi(\kappa)) 1_A + \sum_{j \in J} c_j(\xi(\kappa)) b_j$ is the basis expansion in $A$. Because $c_j(1_A) = 0$ for all $j \in J$, we immediately have $\varepsilon^2 = 0$. For each word $\omega = [j_1,\dots,j_m] \in \mathrm{List}(J)$, set $W_\omega = \varepsilon b_{j_1} \varepsilon \cdots b_{j_m} \varepsilon \in D'$; then $(W_\omega \xi)(\omega \mathbin{+\!\!+} (j :: \kappa)) = c_j(\xi(\kappa)) 1_A$. Expanding left factors (respectively right factors) in $\{b_r\}_{r \in I}$ and using $\varepsilon \cdot 1_A \cdot \varepsilon = \varepsilon^2 = 0$ shows that every element $d \in D'$ admits a unique \emph{right normal form} and a unique \emph{left normal form}:
\[
  d = a_0 + \sum_{(r, \omega) \in I \times \mathrm{List}(J)} b_r W_\omega f_{r,\omega}
    = a'_0 + \sum_{(\omega, r) \in \mathrm{List}(J) \times I} g_{\omega, r} W_\omega b_r
\]
with coefficients $a_0, a'_0, f_{r,\omega}, g_{\omega, r} \in A$, where uniqueness follows by evaluating from the longest word $\omega$ downward against $\delta_{[\ ]} y$ ($y \in A$), using $\dim_k A > 1$ to see that $x \in A$ satisfies $x y \in k \cdot 1_A$ for all $y \in A$ only when $x = 0$. More explicitly, on input $\delta_{[\ ]}y$ read the coefficient of $b_r$ at $\omega\mathbin{+\!\!+}[j]$ for all $j\in J$. It is $c_j(f_{r,\omega}y)$. If the operator vanishes, all these products $f_{r,\omega}y$ are scalar. Taking $y=1$ and then a nonscalar $y$ forces $f_{r,\omega}=0$. The empty coordinate recovers $a_0$. Expanding the remaining right coefficient in the same basis gives independent words $b_r W_\omega b_{r'}$ and regrouping gives the left normal form as well. This proves faithfulness. From the normal forms and $v, w \ne 0$, we obtain $\varepsilon \ne 0$, $v \varepsilon \ne 0$, and $\varepsilon w \ne 0$.

Note next a basic domain property: if $y, s \in A \setminus \{0\}$ satisfy $y s = c \cdot 1_A$ ($c \in k$), then $c \ne 0$ (since $A$ has no zero divisors), so $y(c^{-1} s) = 1_A$, and $((c^{-1} s) y - 1_A)(c^{-1} s) = 0$ implies $(c^{-1} s) y = 1_A$ as well; thus both $y$ and $s$ are two-sided units in $A$. We deduce three key facts over $D'$:
\begin{itemize}
  \item \emph{If $a \in (D')^\iota$ and $d \in D'$ satisfy $(a \cdot v) d = 0$, then $a \cdot v = 0$ or $d = 0$; moreover $(a \cdot v) d \ne 1$.} Write each $a_i$ in right normal form, so $a \cdot v = (e \cdot v) + \sum_{(r,\omega)} b_r W_\omega h_{r,\omega}$ with $e_i \in A$ and $h_{r,\omega} = \sum_{i\in\iota} f_{i,r,\omega} v_i \in \sum_i A v_i$. Suppose $a \cdot v \ne 0$ and $d \ne 0$, choose $\xi \in E$ with $\eta \coloneqq d(\xi) \ne 0$ (to exclude a product equal to $1$, take $\xi=\delta_{[\ ]}1_A$, whose image under $d$ must then be nonzero), and pick a longest word $\kappa_0$ in the support of $\eta$. If all $h_{r,\omega} = 0$, then $e \cdot v \ne 0$ gives $((a \cdot v)\eta)(\kappa_0) = (e \cdot v)\eta(\kappa_0) \ne 0$ in the domain $A$, contradicting $(a \cdot v)d = 0$ (and if $(e \cdot v)\eta = \delta_{[\ ]} 1_A$, then $\eta([\ ])(e \cdot v) = 1_A$ as above, giving $(\eta([\ ])e) \cdot v = 1$, contradicting~\eqref{eq:four-dat}). If some $h_{r,\omega} \ne 0$, choose $(r_0, \omega_0)$ in the support of $h$ with $\mathrm{length}(\omega_0)$ maximal. Because $h_{r_0,\omega_0} \in \sum_i A v_i \setminus \{0\}$ and $\eta(\kappa_0) \ne 0$, the product $h_{r_0,\omega_0} \eta(\kappa_0)$ cannot lie in $k \cdot 1_A$: otherwise $h_{r_0,\omega_0}$ would have a left inverse $y' \in A$, giving $\sum_i (y' f_{i,r_0,\omega_0}) v_i = 1$, contradicting $a' \cdot v \ne 1$ in~\eqref{eq:four-dat}. Hence $c_{j_0}(h_{r_0,\omega_0}\eta(\kappa_0)) \ne 0$ for some $j_0 \in J$, and at the list $\omega_* \coloneqq \omega_0 \mathbin{+\!\!+} (j_0 :: \kappa_0)$ of length $\ge 1$ the $b_{r_0}$-coordinate of $((a \cdot v)\eta)(\omega_*)$ equals $c_{j_0}(h_{r_0,\omega_0}\eta(\kappa_0)) \ne 0$, impossible for both $0$ and $\delta_{[\ ]} 1_A$.
  \item \emph{Symmetrically, if $c \in D'$ and $s \in (D')^\iota$ satisfy $c(w \cdot s) = 0$, then $c = 0$ or $w \cdot s = 0$.} Write $c$ in right normal form and apply it to $\eta = (w \cdot s)(\xi) \ne 0$ ($\kappa \mapsto \sum_j w_j (s_j(\xi)(\kappa)) \in \sum_j w_j A$); if $f_{r_0,\omega_0} \eta(\kappa_0) \in k \cdot 1_A$, then $\eta(\kappa_0)$ would have a right inverse $s' \in A$, giving $w \cdot (s(\xi)(\kappa_0) s') = 1$, contradicting $w \cdot b \ne 1$ in~\eqref{eq:four-dat}.
  \item \emph{Exact annihilators over $D'$:} If $a \cdot v = 0$ for $a \in (D')^\iota$, uniqueness of the right normal form gives $e \cdot v = 0$ and $\sum_i f_{i,r,\omega} v_i = 0$ for every $(r,\omega)$, so~\eqref{eq:four-dat} supplies $c_0, c_{r,\omega} \in A$ with $e = c_0 w$ and $f_{\cdot,r,\omega} = c_{r,\omega} w$, assembling into $c = c_0 + \sum_{r,\omega} b_r W_\omega c_{r,\omega} \in D'$ with $a = c w$. Using the left normal form similarly extends $w \cdot s = 0 \implies s \in v D'$.
\end{itemize}

To verify rigidity of $M \ell_0 = (M v D', D' w M^{-1})$ for $M \in \GL_\iota(D')$: clearly $(c w M^{-1}) \cdot (M v d) = c (w \cdot v) d = 0$. If $s = M v d \ne 0$ and $x \cdot s = 0$, then $d \ne 0$ and $((x M) \cdot v) d = 0$, so $(x M) \cdot v = 0$, giving $x M = c w$ and $x = c w M^{-1} \in D' w M^{-1}$. Symmetrically, if $x = c w M^{-1} \ne 0$ and $x \cdot s = 0$, then $c \ne 0$ and $c(w \cdot (M^{-1} s)) = 0$, so $w \cdot (M^{-1} s) = 0$, giving $M^{-1} s = v d$ and $s = M v d \in M v D'$. Finally, if $\varepsilon e_i \in D' w M^{-1}$ for some $i \in \iota$ and $M \in \GL_\iota(D')$, choose $j \in \iota \setminus \{i\}$ ($n \ge 2$); since $\varepsilon e_i \ne 0$ and $(\varepsilon e_i) \cdot e_j\tr = 0$, rigidity forces $e_j\tr \in M v D'$, so $e_j\tr = M v d$ for some $d \in D'$, whose $j$-th entry reads $1 = (\text{row}_j(M) \cdot v) d$, contradicting $(a \cdot v) d \ne 1$.
\end{proof}

Recall left Fox differentiation~\cite[\S2]{Fox1953}: for a formal word $K \in F(X_1,\allowbreak\dots,\allowbreak X_n)$ and a homomorphism $\chi \colon Q \to A^\times$ from a group $Q$ into the unit group of a ring $A$, the $\chi$-evaluated left Fox derivative row $w = (\partial_1^\chi K(x),\allowbreak \dots,\allowbreak \partial_n^\chi K(x)) \in A^n$ at $x \in Q^n$ is defined recursively on word lists by $\partial_j^\chi(1) = 0$,
\begin{align*}
  \partial_j^\chi(X_i K') &= \delta_{ij} + \chi(x_i)\,\partial_j^\chi(K'),\\
  \partial_j^\chi(X_i^{-1} K') &= \chi(x_i)^{-1}\bigl(\partial_j^\chi(K') - \delta_{ij}\bigr).
\end{align*}
By induction on $K$, Fox's fundamental identity gives $\sum_{j=1}^n \partial_j^\chi K(x)\, (\chi(x_j) - 1) = \chi(K(x)) - 1$, which vanishes whenever $K(x) = 1$.

\begin{theorem}[Domain certificate]\label{thm:domain-cert}
Let $n \ge 2$, let $Q$ be a group, let $x = (x_1,\dots,x_n) \in Q^n$ and $K \in F(X_1,\dots,X_n)$ satisfy $K(x) = 1$ in $Q$, and let $\chi \colon Q \to A^\times$ be a group homomorphism into the units of a nonzero $k$-algebra $A$ ($k$ a field) without zero divisors. Set $v_i = \chi(x_i) - 1 \in A$ ($1 \le i \le n$) as a column and $w_j = \partial_j^\chi K(x) \in A$ ($1 \le j \le n$) as a row. If $v$ and $w$ satisfy the four conditions~\eqref{eq:four-dat} over $A$, then in $C = Q * \langle t\rangle * F(u_1,\dots,u_n)$ the exchange tuples $U = (u_1,\dots,u_n)$ and $V$ of~\eqref{eq:exchange-tuple} satisfy $\delta_{C * \langle z\rangle}(\pad(U), \pad(V)) \le 2|K| + 4n$ and $\delta_C(U, V) = \infty$.
\end{theorem}

\begin{proof}
The padded bound holds by Proposition~\ref{prop:spare-upper}(1). Suppose for contradiction that $\mathrm{Path}_C(U, k_0, V)$ holds for some $k_0 \in \N$. Form $D' = A *_k k[\varepsilon]/(\varepsilon^2)$ with its $\GL_n(D')$-orbit $\mathcal{R}_0$ of $\ell_0 = (v D', D' w)$ from Lemma~\ref{lem:dual-free-product} (identifying $A \hookrightarrow D'$), and let $T \colon (D')^{(\Omega)} \to k^{(\Omega)}$ be the shift of Definition~\ref{def:rigid-line}(2) for a $k$-basis of $D'$, where $\Omega = \mathrm{List}(I') \times \{1,\dots,n\}$. On $E_* \coloneqq (D')^{(\Omega)}$, define the $k$-linear operator $N_\varepsilon(\xi) \coloneqq \varepsilon \otimes T(\varepsilon \xi)$; because $\varepsilon^2 = 0$, we have $\varepsilon(N_\varepsilon(\xi)) = 0$, so $N_\varepsilon \circ N_\varepsilon = 0$ and $\tau_\varepsilon(\xi) \coloneqq \xi + N_\varepsilon(\xi)$ is a bijection of $E_*$ with inverse $\xi - N_\varepsilon(\xi)$.

Let $e^{(1)},\dots,e^{(n)} \in E_*$ be the degree-zero standard basis elements $e^{(i)} = \delta_{([\ ], i)} \cdot 1_{D'}$. Define an affine action $\Psi \colon C \to \mathrm{Sym}(E_*)$ with linear part $\mathrm{Lin} \colon C \to \mathrm{Aut}_k(E_*)$ on the free-product generators of $C = Q * \langle t\rangle * F(u_1,\dots,u_n)$ by:
\begin{itemize}
  \item for $q \in Q$, $\Psi(q)(\xi) = \mathrm{Lin}(q)(\xi) = \chi(q)\xi$;
  \item $\Psi(t)(\xi) = \mathrm{Lin}(t)(\xi) = \tau_\varepsilon(\xi) = \xi + N_\varepsilon(\xi)$;
  \item for $1 \le i \le n$, $\Psi(u_i)(\xi) = \xi + e^{(i)}$ and $\mathrm{Lin}(u_i) = \mathrm{id}_{E_*}$.
\end{itemize}
By induction on words in $C$, $\Psi(c)(\xi + \eta) = \mathrm{Lin}(c)(\xi) + \Psi(c)(\eta)$ for all $c \in C$ and $\xi, \eta \in E_*$. Whenever $r \in C$ acts as pure translation $\Psi(r)(\xi) = \xi + p$ ($p \in E_*$), $r^{-1}$ translates by $-p$, $r_1 r_2$ translates by $p_1 + p_2$, and $c r c^{-1}$ translates by $\mathrm{Lin}(c)(p)$. Pack an $n$-tuple of translations $p = (p_1,\dots,p_n) \in E_*^n$ into a single element $\mathrm{pack}(p) \in ((D')^n)^{(\Omega)}$ by $(\mathrm{pack}(p)(\omega))_i = p_i(\omega)$. Every ordinary move in $C$ preserves $\approx_{\mathcal{R}_0}$ on $\mathrm{pack}(p)$:
\begin{itemize}
  \item Inversion $p_i \mapsto -p_i$ left-multiplies $\mathrm{pack}(p)$ by $\mathrm{diag}(1,\dots,-1,\dots,1) \in \GL_n(D')$.
  \item Right multiplication $p_i \mapsto p_i + p_j$ ($i \ne j$) left-multiplies $\mathrm{pack}(p)$ by $\Id_n + E_{ij} \in \GL_n(D')$.
  \item Conjugation $p_i \mapsto \mathrm{Lin}(c)(p_i)$ decomposes along the generators of $c \in C$: $q \in Q$ left-multiplies row~$i$ by $\chi(q) \in (D')^\times$ via $\mathrm{diag}(1,\allowbreak\dots,\allowbreak\chi(q),\allowbreak\dots,1) \in \GL_n(D')$, $u_j$ acts trivially on $\mathrm{Lin}$, and $t^{\pm 1}$ sends $p_i \mapsto p_i \pm N_\varepsilon(p_i)$, which changes $\mathrm{pack}(p)$ to
  \[
    \mathrm{pack}(p) + (\pm \varepsilon e_i\tr) \otimes T\bigl((\varepsilon e_i)\,\mathrm{pack}(p)\bigr);
  \]
  since $(\varepsilon e_i) \cdot (\pm \varepsilon e_i\tr) = \pm \varepsilon^2 = 0$ and $\varepsilon e_i \notin \bigcup_{\mathcal{R}_0} \Lambda$ by Lemma~\ref{lem:dual-free-product}(2), this is an allowed degree-one $T$-transvection.
\end{itemize}
Thus $\mathrm{Path}_C(U, k_0, V)$ implies $\mathrm{pack}(p^U) \approx_{\mathcal{R}_0} \mathrm{pack}(p^V)$ for the translation tuples $p^U, p^V$ of $U$ and $V$. Clearly $p^U_i = e^{(i)}$, so $m_0 \coloneqq \mathrm{pack}(p^U)$ is supported in degree~$0$ with $m_0([\ ], j) = e_j\tr$. For $V$, induction on $K$ gives $\Psi(K(A))(\xi) = \chi(K(x))\xi + W_0 = \xi + W_0$, where $W_0 = \sum_{j=1}^n w_j e^{(j)}$. Then $\Psi(g) = \tau_\varepsilon \circ (\xi \mapsto \xi - W_0) \circ \tau_\varepsilon^{-1}$ is translation by $-\tau_\varepsilon(W_0) = -(W_0 + N_\varepsilon(W_0))$, and $\Psi(V_i) = \Psi(g)\Psi(A_i)\Psi(g)^{-1}\Psi(x_i)^{-1}$ is translation by
\[
  p^V_i = e^{(i)} + (\chi(x_i) - 1)(W_0 + N_\varepsilon(W_0)) = e^{(i)} + v_i W_0 + v_i \varepsilon \otimes T(\varepsilon W_0).
\]
Set $y' = v \varepsilon \in v D' \setminus \{0\}$, $x' = \varepsilon w \in D' w \setminus \{0\}$, and $E_0 = v w \in M_n(D')$. Because $w \cdot v = 0$, we have $E_0^2 = v(w \cdot v)w = 0$ (so $\Id_n + E_0 \in \GL_n(D')$ with inverse $\Id_n - E_0$) and $w \cdot y' = (w \cdot v)\varepsilon = 0$; moreover $(x' m_0)([\ ], j) = \varepsilon w_j$, so $x' m_0 = \varepsilon W_0 \ne 0$. Direct coordinate evaluation gives
\[
  \mathrm{pack}(p^V) = (\Id_n + E_0)\Bigl(m_0 + y' \otimes T(x' m_0)\Bigr),
\]
because $E_0 m_0$ supplies $v_i W_0$ while $E_0 (y' \otimes T(x' m_0)) = v(w \cdot y') \otimes T(x' m_0) = 0$. Left-multiplying by $(\Id_n + E_0)^{-1} \in \GL_n(D')$ yields $m_0 \approx_{\mathcal{R}_0} m_0 + y' \otimes T(x' m_0)$, contradicting Theorem~\ref{thm:isolation}.
\end{proof}

\section{The formal surface witnesses and the marked one-relator criterion}\label{sec:marked}

\subsection{Self-contained verification of the formal surface witnesses}\label{subsec:surface-witnesses}

We first prove Theorem~\ref{thm:formal-core} directly on the witnesses~\eqref{eq:surface-witness}, following the algebraic construction formalized in Lean~4.37.1 without invoking general one-relator theorems.

\begin{proof}[Proof of Theorem~\ref{thm:formal-core}]
Fix $n \ge 2$ and put $\kappa = \{1,\dots,n-2\}$ (empty when $n = 2$). Let $N_\kappa$ be freely generated by a symbol $p$ and symbols $q_{i,j}$ for $(i,j) \in \kappa \times \Z$. Set $S_j \coloneqq \prod_{i=1}^{n-2} q_{i,j}^2 \in N_\kappa$ (in increasing order of $i$, equal to $1$ when $n = 2$). Define endomorphisms $\sigma, \sigma^{-1} \colon N_\kappa \to N_\kappa$ on the free generators by
\[
  \sigma(p) = S_0^{-1} p,\quad \sigma(q_{i,j}) = q_{i,j+1}, \qquad
  \sigma^{-1}(p) = S_{-1} p,\quad \sigma^{-1}(q_{i,j}) = q_{i,j-1}.
\]
Because $\sigma(S_{-1}) = S_0$ and $\sigma^{-1}(S_0) = S_{-1}$, $\sigma$ and $\sigma^{-1}$ compose to $\mathrm{id}_{N_\kappa}$ in both orders, so $\sigma \in \Aut(N_\kappa)$. Form the semidirect product $Q_n \coloneqq N_\kappa \rtimes_\sigma \Z$ with cyclic generator $y$ acting by $y u y^{-1} = \sigma(u)$ ($u \in N_\kappa$). Set $x = (y, p, q_{1,0}, \dots, q_{n-2,0}) \in Q_n^n$ and $K_{\mathrm{surf}}(X_1,\dots,X_n) = [X_1, X_2] X_3^2 \cdots X_n^2$. Since $q_{i,j} = y^j q_{i,0} y^{-j}$, the entries of $x$ generate $Q_n$, and
\[
  K_{\mathrm{surf}}(x) = y p y^{-1} p^{-1} S_0 = \sigma(p) p^{-1} S_0 = S_0^{-1} p p^{-1} S_0 = 1.
\]
This is the full presentation in~\eqref{eq:surface-witness}. Indeed in the presented group send $q_{i,j}$ to $y^j q_i y^{-j}$ and keep $p,y$. These images satisfy the shift action, including $y p y^{-1}=S_0^{-1}p$, so define an inverse homomorphism from the semidirect product. The two maps compose to the identity on the respective generating sets.

Let $C_n = Q_n * F(G_0)$, where $G_0 = \{t, u_1, \dots, u_n\}$. We use the strong indicability property that \emph{every} nontrivial subgroup has a nontrivial homomorphism to $\Z$. Local indicability usually asks this only for finitely generated subgroups. Free groups have the stronger property by Nielsen--Schreier. It passes from any such group $N_0$ to $N_0\rtimes\Z$ since a subgroup either has nonzero projection or lies in $N_0$. Thus it holds for $Q_n$. We use it twice.
\begin{itemize}
  \item Enlarge $\kappa$ to $\kappa'=\kappa\sqcup G_0$ and extend $\sigma$ to $\sigma'$ by shifting the new letters $q_{g_0,j}$ to $q_{g_0,j+1}$. The formula for $\sigma'(p)$ uses \emph{only the old} square product $S_0$. Embed $Q_n$ by the old generators in $N_{\kappa'}\rtimes_{\sigma'}\Z$ and send $g_0$ to $q_{g_0,0}$. The homomorphism so obtained from $C_n$ has a left inverse fixing the old subgroup and sending $q_{g_0,j}$ to $y^j g_0 y^{-j}$. This respects the extended action precisely because $S_0$ is unchanged. No nontrivial finite cyclic subgroup of the larger semidirect product could map nontrivially to $\Z$, so $C_n$ is torsion-free.
  \item For clarity we give the unique-product argument behind the group-ring step (compare Higman~\cite{Higman1940}). For finite nonempty sets $P,Q\subseteq Q_n$, translate $P$ on the left and $Q$ on the right so both contain $1$. This preserves multiplicities. If the subgroup generated by $P\cup Q$ is trivial the result is immediate. Otherwise use a nonzero homomorphism from it to $\Z$. At least one set has more than one value. A product of maximal value must use the two maximum fibers, whose total cardinality is smaller. Induction on $|P|+|Q|$ gives a uniquely represented product there and hence in $PQ$. Applying this to supports shows that $A=\F_2[Q_n]$ has no zero divisors.
\end{itemize}

Next we verify the four domain-certificate conditions~\eqref{eq:four-dat} over $A = \F_2[Q_n]$ with $\chi \colon Q_n \hookrightarrow A^\times$ the canonical inclusion, $v_i = x_i - 1$, and $w_j = \partial_j^\chi K_{\mathrm{surf}}(x)$:
\begin{enumerate}
  \item \emph{Non-unimodularity:} The augmentation homomorphism $\epsilon \colon \F_2[Q_n] \to \F_2$ ($\sum c_g g \mapsto \sum c_g$) satisfies $\epsilon(v_i) = 1 + 1 = 0$ and $\epsilon(w_j) \equiv \exp_{X_j}(K_{\mathrm{surf}}) \equiv 0 \pmod{2}$ for every $1 \le j \le n$. Hence $\epsilon(a \cdot v) = \epsilon(w \cdot b) = 0 \ne 1$ for all $a, b \in A^n$.
  \item \emph{Derivations out of $Q_n$:} For any left $A$-module $M$ and $m = (m_1,\dots,m_n) \in M^n$ satisfying $\sum_{j=1}^n w_j m_j = 0$, the affine permutations $T_i(z_0) = x_i z_0 + m_i$ of $M$ satisfy $K_{\mathrm{surf}}(T_1,\dots,T_n) = \mathrm{id}_M$, hence extend via $q_{i,j} \mapsto T_1^j T_{2+i} T_1^{-j}$ and $Q_n = N_\kappa \rtimes_\sigma \Z \to \mathrm{Sym}(M)$ to a derivation $\delta \colon Q_n \to M$ ($\delta(h_1 h_2) = \delta(h_1) + h_1 \delta(h_2)$) with $\delta(x_i) = m_i$.
  \item \emph{Left annihilator ($a \cdot v = 0 \implies a \in A w$):} Apply~(2) to $M = A^n / A w$ with $m_i = \overline{e_i}$ (as $\sum_j w_j \overline{e_j} = \overline{w} = 0$) to get $\delta \colon Q_n \to M$, and extend $\F_2$-linearly to $D_0 \colon A \to M$ by $D_0(\sum c_h h) = \sum c_h \delta(h)$. Over $\F_2$, $D_0(h(x_i - 1)) = \delta(h x_i) + \delta(h) = 2\delta(h) + h\delta(x_i) = h m_i$, so $D_0(a_i(x_i - 1)) = a_i m_i$. Thus $a \cdot v = 0$ gives $0 = D_0(\sum_i a_i(x_i - 1)) = \sum_i a_i \overline{e_i} = \overline{a}$ in $A^n / A w$, i.e., $a \in A w$.
  \item \emph{Right annihilator ($w \cdot s = 0 \implies s \in v A$):} Apply~(2) to $M = A$ and $m = s$ to obtain a derivation $\delta \colon Q_n \to A$ with $\delta(x_i) = s_i$. Define $c_0 \colon Q_n \to \F_2$ by $c_0(h) = \mathrm{coeff}_h(\delta(h))$. Extracting the $h$-coefficient from $\delta(h) = \delta(g) + g \delta(g^{-1} h)$ yields $\mathrm{coeff}_h(\delta(g)) = c_0(g^{-1} h) + c_0(h)$ for all $g, h \in Q_n$. Write elements of $Q_n$ uniquely as $y^j u$ ($j \in \Z$, $u \in N_\kappa$) and put $\varphi_j(u) = c_0(y^j u)$. Finite support of $\delta(y)$ gives an integer $J \ge 1$ such that $\varphi_{j-1}(u) + \varphi_j(u) = 0$ whenever $|j| \ge J$; hence $\varphi_j = \varphi_J =: f_+$ for all $j \ge J$, $\varphi_j = \varphi_{-J} =: f_-$ for all $j \le -J$, and $e_B \coloneqq \sum_{u\in N_\kappa} (f_+(u) + f_-(u)) u \in \F_2[N_\kappa]$ has finite support. To see the finiteness, consecutive slices differ only on the corresponding finite slice of $\delta(y)$, so each $\varphi_j-f_-$ has finite support. For $u_0\in N_\kappa$, define
  \[
    d_B(u_0)=\sum_{u\in N_\kappa}\bigl(f_-(u_0^{-1}u)+f_-(u)\bigr)u.
  \]
  The displayed coefficients are the $y^{-J}u$ coefficients of $\delta(\sigma^{-J}(u_0))$. In fact, for $b\in N_\kappa$, the $y^j u$ coefficient of $\delta(b)$ is
  \[
    \varphi_j\bigl((\sigma^{-j}b)^{-1}u\bigr)+\varphi_j(u).
  \]
  Thus $d_B$ takes values in $B=\F_2[N_\kappa]$. Adding the two differences through an intermediate translate gives the left cocycle rule $d_B(ab)=d_B(a)+a\,d_B(b)$. Choose $L\ge J$ so the slices at $|j|\ge L$ vanish for $\delta(p)$ and all $\delta(q_{i,0})$. For these generators $b$ and $m\ge L$, the slices at $-m$ and $m$ give respectively
  \[
    d_B(\sigma^m b)=0,\qquad
    d_B(\sigma^{-m} b)=(\sigma^{-m} b+1)e_B,
  \]
  since the difference between the two limiting functions is the coefficient function of $e_B$.

  On $B = \F_2[N_\kappa]$, define for each free generator $x_0$ of $N_\kappa$ the right Fox derivative $\mathrm{rfox}_{x_0} \colon B \to B$ via the lower-triangular representation $\rho_{x_0}(u_0) = \bigl(\begin{smallmatrix}u_0 & 0\\ \mathrm{rfox}_{x_0}(u_0) & 1\end{smallmatrix}\bigr)$ sending a free generator $z_0$ to $\bigl(\begin{smallmatrix}z_0 & 0\\ \delta_{z_0,x_0} & 1\end{smallmatrix}\bigr)$. Matrix multiplication yields the product rule
  \[
    \mathrm{rfox}_{x_0}(\alpha \beta) = \mathrm{rfox}_{x_0}(\alpha)\,\beta + \epsilon(\alpha)\,\mathrm{rfox}_{x_0}(\beta) \qquad (\alpha, \beta \in B).
  \]
  For any finite list $\ell = [z_1,\dots,z_r]$ of \emph{distinct} free generators of $N_\kappa$ with square product $\mathrm{sq}(\ell) = z_1^2 \cdots z_r^2$, we have
  \[
    d_B\bigl(z_1^2 \mathrm{sq}(\ell')\bigr) = (1 + z_1)d_B(z_1) + z_1^2 d_B\bigl(\mathrm{sq}(\ell')\bigr).
  \]
  Here $\ell=[z_1]\mathbin{+\!\!+}\ell^\prime$ is nonempty and the formula follows from the left cocycle rule. The empty list gives $d_B(1)=0$. Because $\epsilon(1 + z_1) = 0$ in $\F_2$ and $\epsilon(z_1^2) = 1$, applying $\mathrm{rfox}_{x_0}$ shows first by induction that $\mathrm{rfox}_{x_0}(d_B(\mathrm{sq}(\ell))) = 0$ whenever $x_0 \notin \ell$, and second that if $d_B(\mathrm{sq}(\ell)) = 0$ then $0 = \mathrm{rfox}_{z_1}(d_B(\mathrm{sq}(\ell))) = d_B(z_1) + (1 + z_1)d_B(\mathrm{sq}(\ell'))$, whence $d_B(z_1) = (1 + z_1)d_B(\mathrm{sq}(\ell'))$ and
  \[
    0 = (1 + z_1)^2 d_B(\mathrm{sq}(\ell')) + z_1^2 d_B(\mathrm{sq}(\ell')) = (1 + z_1^2 + z_1^2)d_B(\mathrm{sq}(\ell')) = d_B(\mathrm{sq}(\ell')),
  \]
  forcing $d_B(z_\nu) = 0$ for every $z_\nu \in \ell$ by induction.

  Now iterate $\sigma^m(p) = S_m \sigma^{m+1}(p)$ to write $P \coloneqq \sigma^{-L}(p) = W_{-L, 2L}\,\sigma^L(p) = W_{-L, L}\,p$, where $W_{a,m} = \prod_{j=a}^{a+m-1} S_j$ is the square product of the distinct generators $q_{i,j}$ ($a \le j < a + m$, omitting $p$). Applying $d_B$ to $P = W_{-L,2L}\sigma^L(p)$ with $d_B(\sigma^L(p)) = 0$ gives $d_B(W_{-L,2L}) = (P + 1)e_B$. Since $p$ does not appear in $W_{-L,2L}$ or $W_{-L,L}$, we have $\mathrm{rfox}_p(d_B(W_{-L,2L})) = 0$, $\mathrm{rfox}_p(P) = \mathrm{rfox}_p(W_{-L,L})p + 1 \cdot 1 = 1$, and $\epsilon(P + 1) = 0$, so
  \[
    0 = \mathrm{rfox}_p\bigl((P + 1)e_B\bigr) = \mathrm{rfox}_p(P + 1)\,e_B + \epsilon(P + 1)\,\mathrm{rfox}_p(e_B) = e_B.
  \]
  Thus $e_B = 0$ ($f_+ = f_-$) and $d_B(W_{-L,2L}) = 0$, which forces $d_B(q_{i,j}) = 0$ for $-L \le j < L$ (as well as $|j| \ge L$ since $e_B = 0$) and then $0 = d_B(P) = W_{-L,L} d_B(p)$, so $d_B(p) = 0$. Therefore $d_B \equiv 0$, meaning $f_-(u) = f_-(1)$ is constant on $N_\kappa$, and $c_0(h) + f_-(1)$ has finite support on $Q_n$ since there are only finitely many intermediate slices, each differing from $f_-$ on a finite set. Setting $c = \sum_{h\in Q_n} (c_0(h) + f_-(1)) h \in A$ gives
  \[
    (x_i - 1)c = \sum_{h\in Q_n} \bigl(c_0(x_i^{-1} h) + c_0(h)\bigr) h = \delta(x_i) = s_i \qquad (1 \le i \le n).
  \]
\end{enumerate}

Theorem~\ref{thm:domain-cert} now gives $\mathrm{Path}_{C_n * \langle z\rangle}(\pad(U), k, \pad(V))$ for some $k \in \N$ and $\neg \exists k,\, \mathrm{Path}_{C_n}(U, k, V)$. Corollary~\ref{cor:spare-collapse}(1) yields $\ncl{U}_{C_n} = \ncl{V}_{C_n}$. Finally, the homomorphism $f_t \colon C_n \to \Z$ killing $Q_n$ and $u_1,\dots,u_n$ while sending $t \mapsto 1$ annihilates $U$, so $\ncl{U}_{C_n} \le \ker f_t$, whereas $f_t(t) = 1 \ne 0$; thus $t \notin \ncl{U}_{C_n} = \ncl{V}_{C_n}$, proving that neither $U$ nor $V$ normally generates $C_n$. In the formal proof the square indices run through a list of all elements of $\mathrm{Fin}(n-2)$ without repetition. We number them in list order. The indices for $y,p$ and the square letters form a twice-optioned type. An arbitrary bijection from $\mathrm{Fin}(n)$ reindexes both tuples together. This is the identification of path problems in Remark~\ref{rem:move-restrictions}, with no free permutation step.
\end{proof}

\subsection{Proof of the marked one-relator exchange criterion}\label{subsec:marked-proof}

Before proving Theorem~\ref{thm:marked-criterion}, we record the specialization showing why its marked-quotient hypothesis cannot be weakened to the bare word equation $K(x) = 1$.

\begin{example}[Unmarked word-equation specialization]\label{ex:unmarked-counterexample}
Take $n = 2$ and $K(X_1, X_2) = [X_1, X_2] \in F(X_1, X_2)$. Then $K \ne 1$ is not a proper power, and $K$ belongs to no proper free factor of $F(X_1, X_2)$: any proper nontrivial free factor of $F_2$ has rank~$1$, generated by a primitive element whose nontrivial powers project to nonzero elements of $F_2^{\mathrm{ab}} \cong \Z^2$, whereas $K \in [F_2, F_2]$ has trivial abelianization. Nevertheless, in the torsion-free free group $C_0 = \langle t\rangle * F(u_1, u_2)$, setting $x_1 = x_2 = 1$ satisfies $K(x_1, x_2) = 1$ and yields $A_i = u_i$, $g = t [u_1, u_2]^{-1} t^{-1}$, and $V_i = g u_i g^{-1}$ ($i = 1, 2$), which reaches $U = (u_1, u_2)$ in \emph{zero} right multiplications (two free conjugations by $g^{-1}$). Notice also that this trivial-cost pair is the homomorphic image of the obstructed torus exchange of Theorem~\ref{thm:formal-core} ($n = 2$) under the projection $Q_2 * \langle t\rangle * F(u_1,u_2) \twoheadrightarrow \langle t\rangle * F(u_1,u_2)$ killing $Q_2$, illustrating that non-reachability cannot be pushed forward along homomorphisms.
\end{example}

\begin{proof}[Proof of Theorem~\ref{thm:marked-criterion}]
Write $F(X) = F(X_1,\dots,X_n)$ and $H = F(X)/\ncl{K}$. Let $K_0 = w_0 K w_0^{-1}$ ($w_0 \in F(X)$) be the cyclically reduced conjugate of $K$; then $\ncl{K} = \ncl{K_0}$, and because $K$ is nontrivial and not a proper power in $F(X)$, $K_0$ is a nonempty cyclically reduced non-power.

\emph{Part~(1).} By the Karrass--Magnus--Solitar torsion theorem for one-relator groups~\cite{KMS1960} (see also~\cite[Theorem~2.2.10]{LNB2025}), $H = F(X)/\ncl{K_0}$ is torsion-free, and hence the free product $C = H * \langle t\rangle * F(u_1,\dots,u_n)$ is torsion-free by free-product normal form~\cite[Ch.~IV, \S1]{LS1977}. By Proposition~\ref{prop:spare-upper}, $\delta_{C * \langle z\rangle}(\pad(U), \pad(V)) \le 2|K| + 4n$ and $\ncl{U}_C = \ncl{V}_C$. Since $C = (H * \langle t\rangle) * F(u_1,\dots,u_n)$, killing $U = (u_1,\dots,u_n)$ leaves $C/\ncl{U}_C \cong H * \langle t\rangle$ (nontrivial because $t$ has infinite order), and after genuine padding $\pad(U) = (z, u_1, \dots, u_n)$ in $C * \langle z\rangle = (H * \langle t\rangle) * F(z, u_1, \dots, u_n)$, killing $\pad(U)$ likewise leaves $H * \langle t\rangle$.

\emph{Part~(2), positive direction ($\Leftarrow$).} Suppose $K$ lies in a proper free factor of $F(X)$ (this direction requires no non-power assumption on $K$). Extending a free basis of that factor to a free basis of $F(X)$ yields $\alpha \in \Aut(F(X))$ such that $K' \coloneqq \alpha^{-1}(K)$ omits the last letter $X_n$. Let $(A', x')$ be the simultaneous evaluation of $(\alpha(X_1),\dots,\alpha(X_n))$ on $(A, x)$; by Lemma~\ref{lem:nielsen-transport}, $U \sim_C U'$ and $V \sim_C V'$, where $U'_i = A'_i (x'_i)^{-1}$, $V'_i = g A'_i g^{-1} (x'_i)^{-1}$, $K'(x') = K(x) = 1$, and $g = t K'(A')^{-1} t^{-1}$. Because $K'$ does not mention $X_n$, we may view $K' = K'(X_1,\dots,X_{n-1})$ as a word in the first $n - 1$ letters satisfying $K'(x'_1,\dots,x'_{n-1}) = 1$ with the same conjugator $g = t K'(A'_1,\dots,A'_{n-1})^{-1} t^{-1}$. Apply Proposition~\ref{prop:spare-upper}(1) to the first $n - 1$ rows $(U'_1,\dots,U'_{n-1})$ using slot~$n$ (holding $z_n \coloneqq U'_n$) as the spare row: finitely many ordinary moves in $C^n$ carry $U'$ to $(V'_1, \dots, V'_{n-1}, U'_n)$ with slot~$n$ restored to $U'_n$. Now pass to the quotient $\overline{C} \coloneqq C / N_n$, where $N_n = \ncl{V'_1,\dots,V'_{n-1}}_C$. In $\overline{C}$ we have $\overline{V'_i} = 1$, i.e., $\overline{g A'_i g^{-1}} = \overline{x'_i}$ for all $1 \le i \le n - 1$; evaluating $K'$ gives
\[
  \overline{g K'(A'_1,\dots,A'_{n-1}) g^{-1}} = K'\bigl(\overline{x'_1},\dots,\overline{x'_{n-1}}\bigr) = \overline{K'(x'_1,\dots,x'_{n-1})} = 1.
\]
Thus $\overline{K'(A')} = 1$, whence $\overline{g} = \overline{t K'(A')^{-1} t^{-1}} = 1$ in $\overline{C}$, and therefore
\[
  \overline{V'_n} = \overline{g A'_n g^{-1} (x'_n)^{-1}} = \overline{A'_n (x'_n)^{-1}} = \overline{U'_n} \qquad\text{in }\overline{C} = C/N_n.
\]
By Lemma~\ref{lem:derived-moves}(4), $(V'_1,\dots,V'_{n-1}, U'_n) \sim_C (V'_1,\dots,V'_{n-1}, V'_n) = V'$, so $U \sim_C U' \sim_C V' \sim_C V$ and $\delta_C(U, V) < \infty$.

\emph{Parts~(2) ($\Rightarrow$) and~(3), negative direction and overgroup persistence.} Assume $K$ lies in no proper free factor of $F(X)$. Note first that for any field $k$, $k[H]$ has no zero divisors by the Lewin--Lewin division-ring embedding theorem for torsion-free one-relator group algebras~\cite{LewinLewin1978} (see~\cite[Theorem~2.4.13]{LNB2025}). Alternatively, torsion-free one-relator groups are locally indicable by Brodski{\u\i} and Howie~\cite{Brodskii1984,Howie1982}, as summarized in~\cite[Theorem~2.2.11]{LNB2025}. The finite-set argument in Section~\ref{subsec:surface-witnesses} uses only finitely generated subgroups. Taking $Q=H$ and $\iota=\mathrm{id}_H$ therefore recovers the negative direction of~(2) from~(3).

Let $\iota \colon H \hookrightarrow Q$ be an embedding into a group $Q$ such that $A \coloneqq k[Q]$ has no zero divisors over a field $k$. Identify $H$ with its image $\iota(H) \le Q$, so $k[H] \subseteq k[Q]$, and let $\chi \colon Q \hookrightarrow A^\times$ be the canonical inclusion, $v_i = x_i - 1 \in k[H] \subseteq A$, and $w_j = \partial_j^\chi K(x) \in k[H] \subseteq A$. Note that $K = w_0^{-1} K_0 w_0$ with $K_0(x) = 1$ gives $\partial_j^\chi K(x) = \overline{w_0}^{-1} \partial_j^\chi K_0(x)$ in $k[H]$; because $\overline{w_0}^{-1} \in H \subseteq A^\times$ is a unit, replacing $w$ by $w^{(0)} = \overline{w_0} w$ scales the row on the left by a unit without changing~\eqref{eq:four-dat} or altering the original exchange tuple $\widetilde{V}$. By Theorem~\ref{thm:domain-cert}, it suffices to verify the four conditions~\eqref{eq:four-dat} for $(v, w)$ over $A = k[Q]$:
\begin{enumerate}
  \item \emph{$H$ has one end:} Since $n \ge 2$ and $H^{\mathrm{ab}}$ is the quotient of $\Z^n$ by a single vector, $\rk_{\Z}(H^{\mathrm{ab}}) \ge n - 1 \ge 1$, so $H$ is infinite. Because conjugates of proper free factors are proper free factors, in \emph{every} free basis of $F(X)$ the cyclically reduced conjugate of $K_0$ involves all $n$ basis letters; by Magnus's Freiheitssatz~\cite{Magnus1930} (see~\cite[Theorem~2.2.1]{LNB2025}), every proper free factor of $F(X)$ injects into $H$. Suppose $H \cong H_1 * H_2$ were a nontrivial free-product splitting. By the Grushko--Wagner theorem~\cite[Theorem~1.B.5]{Stallings1971}, the surjection $F(X) \twoheadrightarrow H_1 * H_2$ lifts to a free decomposition $F(X) = F_1 * F_2$ mapping $F_1 \twoheadrightarrow H_1$ and $F_2 \twoheadrightarrow H_2$. Since $H_1, H_2 \ne 1$, both $F_1$ and $F_2$ are proper free factors of $F(X)$, hence inject into $H$; thus $F_1 \xrightarrow{\sim} H_1$ and $F_2 \xrightarrow{\sim} H_2$ are isomorphisms, forcing $F(X) \xrightarrow{\sim} H$ and contradicting $K \ne 1$ (compare Shenitzer~\cite{Shenitzer1955}). Nor can $H$ be infinite cyclic: if $H \cong \Z$, integer row reduction on $\Z^n \twoheadrightarrow \Z$ would produce a free basis of $F(X)$ whose last generator maps to $1 \in H$, contradicting injectivity of proper free factors. Since $H$ is finitely generated, infinite, torsion-free, freely indecomposable, and not infinite cyclic, Stallings's ends theorem~\cite[Theorem~5.B.1]{Stallings1971} implies that $H$ has exactly one end.
  \item \emph{Exactness of left and right Fox annihilators over $k[H]$:} Let $Y$ be the standard presentation $2$-complex of $\langle X_1,\dots,X_n \mid K\rangle$ (one $0$-cell, $n$ oriented $1$-cells, one $2$-cell) and $\widetilde{Y}$ its universal cover, on which $H$ acts freely on the left. Writing cellular chains $C_2(\widetilde{Y}; k) \to C_1(\widetilde{Y}; k) \to C_0(\widetilde{Y}; k)$ as rows over $D_H \coloneqq k[H]$, the boundary maps are $d \mapsto d w$ ($D_H \to D_H^n$) and $a \mapsto a \cdot v$ ($D_H^n \to D_H$). Because $\pi_1(\widetilde{Y}) = 1$, $H_1(\widetilde{Y}; k) = 0$ without any asphericity assumption, so $a \cdot v = 0 \implies a \in D_H w$ for all $a \in D_H^n$.

  Dualizing $\mathrm{Hom}_{D_H}(C_\bullet(\widetilde{Y}; k), D_H)$ on columns gives $d \mapsto v d$ ($D_H \to D_H^n$) and $b \mapsto w \cdot b$ ($D_H^n \to D_H$). Associate to each left $D_H$-linear cochain $\psi \colon C_r(\widetilde{Y}; k) \to D_H$ the scalar cochain $\widehat{\psi} \colon \text{($r$-cells of $\widetilde{Y}$)} \to k$ sending each lifted cell $h E_\alpha$ ($h \in H$) to the identity coefficient $\mathrm{coeff}_1(\psi(h E_\alpha)) = \mathrm{coeff}_{h^{-1}}(\psi(E_\alpha))$. Because $Y$ has finitely many cells in dimensions $0, 1, 2$, $\psi \mapsto \widehat{\psi}$ is an isomorphism of cochain complexes onto the compactly (finitely) supported cellular cochains $C_c^\bullet(\widetilde{Y}; k)$. Suppose $b \in D_H^n$ satisfies $w \cdot b = 0$; then its $1$-cochain $\widehat{\psi}_b$ is closed on $\widetilde{Y}$, so its sum around every lifted $2$-cell boundary vanishes. Every finite edge cycle is a sum of such boundaries since $H_1(\widetilde Y;k)=0$. Integration from the base vertex along edges of the \emph{connected} Cayley graph $\widetilde Y^{(1)}$ therefore defines a path-independent function $f\colon H\to k$ whose coboundary is $\widehat{\psi}_b$. Outside the finite set of edges supporting $\widehat{\psi}_b$, $f$ is locally constant on connected components. Removing a finite subgraph from the locally finite one-ended Cayley graph $\widetilde{Y}^{(1)}$ leaves finitely many connected components, \emph{unique} among which is one infinite component $U_\infty$. Subtracting the constant value $c_\infty$ of $f$ on $U_\infty$ yields a finitely supported $0$-cochain $f - c_\infty$ with the same coboundary $\widehat{\psi}_b$, which corresponds under $\psi \mapsto \widehat{\psi}$ to an element $d \in D_H$ satisfying $b = v d$.
  \item \emph{Coset extension from $k[H]$ to $A = k[Q]$:} Choose left-coset representatives $R_L \subseteq Q$ for $Q/H$ ($Q = \bigsqcup_{r \in R_L} r H$); then every $a \in A^n$ decomposes uniquely as $a = \sum_{r \in R_L} r a^{(r)}$ with $a^{(r)} \in D_H^n$. Since $v \in D_H^n$, $a \cdot v = \sum_{r \in R_L} r(a^{(r)} \cdot v) = 0$ forces $a^{(r)} \cdot v = 0$ for each $r$, whence $a^{(r)} = c_r w$ ($c_r \in D_H$) and $a = (\sum_{r \in R_L} r c_r) w \in A w$. Similarly, choosing right-coset representatives $R_R \subseteq Q$ for $H \backslash Q$ ($Q = \bigsqcup_{r \in R_R} H r$), every column $b \in A^n$ decomposes uniquely as $b = \sum_{r \in R_R} b^{(r)} r$ with $b^{(r)} \in D_H^n$; since $w \in D_H^n$, $w \cdot b = \sum_{r \in R_R} (w \cdot b^{(r)}) r = 0$ forces $w \cdot b^{(r)} = 0$, whence $b^{(r)} = v d_r$ ($d_r \in D_H$) and $b = v (\sum_{r \in R_R} d_r r) \in v A$.
  \item \emph{Non-unimodularity over $A = k[Q]$:} The augmentation $\epsilon \colon k[Q] \to k$ kills every $v_i = x_i - 1$, so $\epsilon(a \cdot v) = 0 \ne 1$ for all $a \in A^n$. Finally, suppose for contradiction that $w \cdot b = 1$ for some column $b \in A^n$. Then every column of the $n \times n$ matrix $\Id_n - b w \in M_n(A)$ satisfies $w (\Id_n - b w) = w - (w \cdot b) w = 0$. By~(3), each column of $\Id_n - b w$ lies in $v A$, so $\Id_n - b w = v d$ for some row $d \in A^n$. Applying $\epsilon$ entrywise over $k$ (using $\epsilon(v) = 0$) gives $\Id_n = \epsilon(b)\epsilon(w) \in M_n(k)$, expressing the identity matrix of size $n \ge 2$ as an outer product of rank at most~$1$ over the field $k$, a contradiction.
\end{enumerate}
All hypotheses of Theorem~\ref{thm:domain-cert} are therefore satisfied over $k[Q]$, completing the proof of Theorem~\ref{thm:marked-criterion}.
\end{proof}

\section{Balanced presentations with unbounded ordinary cost}\label{sec:balanced}

We now turn to the balanced application in $F_n = F(a_1,\dots,a_n)$ ($n \ge 2$) with $U = (a_1,\dots,a_n)$, $c_n$, $K_n = [X_n, c_n]$, and $P_n(x, t) = (V_1,\dots,V_n)$ given by
\begin{equation}\label{eq:balanced-family}
  A_i = a_i x_i,\qquad g = t K_n(A)^{-1} t^{-1},\qquad V_i = g A_i g^{-1} x_i^{-1},
\end{equation}
defined whenever $x \in F_n^n$ satisfies $K_n(x) = 1$ and $t \in F_n$.

\subsection{Ordinary triviality of all solutions and power-subfamily upper bounds}\label{subsec:balanced-upper}

\begin{lemma}[Universal ordinary triviality and power bound]\label{lem:all-solutions-trivial}
Fix $n \ge 2$ and $F_n = F(a_1,\dots,a_n)$.
\begin{enumerate}
  \item For every $x \in F_n^n$ with $K_n(x) = 1$ and every $t \in F_n$, the tuple $P_n(x,t)$ is ordinarily trivial in $F_n$, normally generates $F_n$, and satisfies~\eqref{eq:one-pair-budget}.
  \item If $x_n = c_n(x_1,\dots,x_{n-1})^m$ for some $m \in \Z$, then $\delta_{F_n}(U, P_n(x,t)) \le 2|m|d_n + 4(n-1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The one-pair stabilized bound $2|K_n| + 4n$ ($16$ for $n = 2$, and $2(4n-2) + 4n = 12n - 4$ for $n \ge 3$) follows directly from Proposition~\ref{prop:spare-upper}(1). For ordinary triviality of $P_n(x,t)$ in $F_n$, let $E = \langle x_1,\dots,x_n\rangle \le F_n$ and let $\psi \colon F(X_1,\dots,X_n) \twoheadrightarrow E$ send $X_i \mapsto x_i$. By Nielsen--Schreier, $E$ is a free group; viewing $E$ as a free product of $\rk(E)$ infinite cyclic factors, apply the Grushko--Wagner theorem~\cite[Theorem~1.B.5]{Stallings1971} to split $F(X_1,\dots,X_n)$ into preimage free factors and run the integer Euclidean algorithm inside each factor (for $\rk(E) \in \{0, 1\}$, Euclidean reduction or the identity suffices directly). This supplies $\alpha \in \Aut(F(X_1,\dots,X_n))$ such that the transformed tuple $x'_i = \alpha(X_i)(x)$ consists of a free basis of $E$ together with $n - \rk(E)$ identity entries~$1$. We must have $\rk(E) < n$, because if $\rk(E) = n$ then $\psi \circ \alpha$ would send a rank-$n$ free basis onto a rank-$n$ free basis and hence be an isomorphism, contradicting $(\psi \circ \alpha)(\alpha^{-1}(K_n)) = K_n(x) = 1$ with $K_n \ne 1$. Permuting a blank entry to the last position if necessary, we obtain $\alpha \in \Aut(F(X_1,\dots,X_n))$ with $x'_n = 1$.

Transport $(A, x)$ and $(g A g^{-1}, x)$ simultaneously along $\alpha$ using Lemma~\ref{lem:nielsen-transport}: then $U \sim_{F_n} U'$ and $P_n(x,t) \sim_{F_n} V'$, where $U'_i = A'_i (x'_i)^{-1}$, $V'_i = g A'_i g^{-1} (x'_i)^{-1}$, $K' = \alpha^{-1}(K_n)$ satisfies $K'(x') = 1$, and $g = t K'(A')^{-1} t^{-1}$. Because $x'_n = 1$, row~$n$ begins at $U'_n = A'_n$ and ends at $V'_n = g A'_n g^{-1}$. Form a word $K_0 \in F(X_1,\dots,X_{n-1})$ by deleting all occurrences of $X_n^{\pm 1}$ from $K'$. Since $x'_n = 1$, $K_0(x'_1,\allowbreak\dots,\allowbreak x'_{n-1}) =\allowbreak K'(x'_1,\allowbreak\dots,\allowbreak x'_{n-1}, 1) = 1$ still holds in $F_n$, defining a (possibly different) conjugator $g_0 \coloneqq\allowbreak t K_0(A'_1,\allowbreak\dots,\allowbreak A'_{n-1})^{-1} t^{-1}$. Execute three steps in $F_n^n$:
\begin{itemize}
  \item First, apply Proposition~\ref{prop:spare-upper}(1) to the first $n - 1$ rows $(U'_1,\allowbreak\dots,\allowbreak U'_{n-1})$ with word $K_0$ and slot~$n$ (holding $A'_n$) as the spare row, reaching
  \[
    \bigl(g_0 A'_1 g_0^{-1} (x'_1)^{-1},\ \dots,\ g_0 A'_{n-1} g_0^{-1} (x'_{n-1})^{-1},\ A'_n\bigr)
  \]
  with slot~$n$ restored to $A'_n$.
  \item Second, observe that modulo $\ncl{A'_n}_{F_n}$ we have $A'_n \equiv 1$, hence $K'(A'_1,\allowbreak\dots,\allowbreak A'_n) \equiv\allowbreak K_0(A'_1,\allowbreak\dots,\allowbreak A'_{n-1})$ and $g_0 \equiv g \pmod{\ncl{A'_n}_{F_n}}$. Consequently, for each $1 \le i \le n - 1$,
  \[
    g_0 A'_i g_0^{-1} (x'_i)^{-1} \equiv g A'_i g^{-1} (x'_i)^{-1} = V'_i \pmod{\ncl{A'_n}_{F_n}}.
  \]
  Using the single current donor row $A'_n$ in slot~$n$ (without touching rows $1,\allowbreak\dots,\allowbreak n-1$ as donors), Lemma~\ref{lem:derived-moves}(4) converts each of the first $n - 1$ rows to $V'_i$, reaching $(V'_1,\allowbreak\dots,\allowbreak V'_{n-1},\allowbreak A'_n)$.
  \item Third, conjugate slot~$n$ by $g$ (cost~$0$) to turn $A'_n$ into $g A'_n g^{-1} = V'_n$.
\end{itemize}
Notice that conjugating the spare slot~$n$ \emph{last} avoids ever needing the target word $V'_n$ before it has been produced. Reversing the Lemma~\ref{lem:nielsen-transport} moves yields $U \sim_{F_n} P_n(x,t)$, and Lemma~\ref{lem:derived-moves}(5) gives $\ncl{P_n(x,t)}_{F_n} = \ncl{U}_{F_n} = F_n$.

(2) Suppose $x_n = c_n(x_1,\dots,x_{n-1})^m$ ($m \in \Z$). Set $d_0 \coloneqq c_n(A_1,\allowbreak\dots,\allowbreak A_{n-1}) \in F_n$ and $B \coloneqq A_n d_0^{-m}$. Starting from $V = P_n(x,t)$, note that $V_n = g A_n g^{-1} c_n(x)^{-m}$ and that $(g A_i g^{-1}) x_i^{-1} = V_i$ for $1 \le i \le n - 1$. Scanning the suffix $c_n(x)^{-m}$ of formal length $|m| d_n$ in slot~$n$ and replacing each $x_i^{\pm 1}$ ($1 \le i \le n - 1$) by $(g A_i g^{-1})^{\pm 1}$ using donors $V_1,\dots,V_{n-1}$ costs $|m| d_n$ products and turns slot~$n$ into $g A_n g^{-1}\allowbreak (g d_0 g^{-1})^{-m} =\allowbreak g B g^{-1}$. Conjugating slot~$n$ by $g^{-1}$ (cost~$0$) leaves $B$ in slot~$n$. Since $d_0$ commutes with $d_0^m$, we have $[A_n, d_0] = [B d_0^m, d_0] = [B, d_0]$, whence
\[
  g = t [A_n, d_0]^{-1} t^{-1} = t [d_0, B] t^{-1} = (t d_0)\, B\, (t d_0)^{-1} \cdot t\, B^{-1}\, t^{-1}
\]
is a product of two signed conjugates of $B$. For each $1 \le i \le n - 1$, $V_i = g a_i (x_i g^{-1} x_i^{-1})$ is reduced to $a_i$ in $4$ products using donor $B$ in slot~$n$ ($2$ left insertions cancelling $g$ and $2$ right insertions cancelling $x_i g^{-1} x_i^{-1}$), costing $4(n-1)$ products in total. Finally, with $a_1,\dots,a_{n-1}$ now in slots $1,\dots,n-1$ ($A_i x_i^{-1} = a_i$), scanning the suffix $d_0^{-m} = c_n(A_1,\dots,A_{n-1})^{-m}$ of $B = A_n d_0^{-m}$ in slot~$n$ and replacing each $A_i^{\pm 1}$ by $x_i^{\pm 1}$ costs $|m| d_n$ products and turns slot~$n$ into $A_n c_n(x)^{-m} = A_n x_n^{-1} = a_n$. By Lemma~\ref{lem:derived-moves}(2), reversing this path gives $\delta_{F_n}(U, P_n(x,t)) \le 2|m| d_n + 4(n-1)$.
\end{proof}
The construction in part~(2) uses only the identities $A_i=a_i x_i$ and $x_n=c_n(x)^m$ and the group operations. In particular it also proves finiteness of the cost in any group containing the indicated parameters.

\subsection{The centralizer-extension exponent lift}\label{subsec:exponent-lift}

To prove lower bounds on $\delta_{F_n}(U, P_n(x,t))$, we lift large powers $c^m$ in finite triangular equation systems over a free group $G$ into the centralizer HNN/amalgamated extension $\widehat{G} = \langle G, y \mid [y, c] = 1\rangle$, assigning one unknown per long periodic overlap length along translated axes in the Cayley tree (compare Bulitko-type periodicity arguments such as Touikan~\cite[Theorems~1.1 and~1.3]{Touikan2014}, which bound periodic runs inside $G$ itself without producing this centralizer-extension lift).

\begin{lemma}[Centralizer-extension exponent lift]\label{lem:exponent-lift}
Let $G$ be a free group with a fixed free basis, let $c \in G$ be a nontrivial \emph{cyclically reduced} word of length $\ell = |c|$ that is not a proper power in $G$, and let $k \ge 4$ be an integer. Consider a system $\Sigma$ over $G$ consisting of $\tau \ge 0$ signed product equations $u_\nu^{\epsilon_{\nu,1}} v_\nu^{\epsilon_{\nu,2}} =\allowbreak w_\nu^{\epsilon_{\nu,3}}$ ($1 \le \nu \le \tau$, $\epsilon_{\nu,r} \in \{\pm 1\}$, where variables may repeat or coincide) together with assignments fixing certain slots to constants in $G$ of freely reduced length strictly less than $k\ell$. Suppose $\Sigma$ admits a solution in $G$ in which a designated variable $X$ takes the value $X = c^m$ for an integer $m \in \Z$ satisfying
\begin{equation}\label{eq:lift-threshold}
  |m| > \max\bigl\{\,k - 1,\ 3\tau(2k - 1)\,27^\tau\,\bigr\}.
\end{equation}
Then $\Sigma$ admits a solution in $\widehat{G} \coloneqq \langle G, y \mid [y, c] = 1\rangle$ preserving all constant assignments and giving $X$ the value $c^m y^M$ for some strictly positive integer $M > 0$.
\end{lemma}

\begin{proof}
Let $\mathcal{T}$ be the Cayley tree of $G$ with respect to its fixed free basis, and let $L \subseteq \mathcal{T}$ be the bi-infinite reduced axis of the cyclically reduced word $c$, oriented in the direction of positive $c$-translation. Because tree inversions fix a point (a vertex or edge midpoint) and $G$ acts freely on vertices and edges of $\mathcal{T}$, the setwise stabilizer of $L$ in $G$ preserves its orientation, and since $c$ is not a proper power, $\mathrm{Stab}_G(L) = \langle c\rangle$. Moreover, any two distinct left translates $h_1 L \ne h_2 L$ ($h_1, h_2 \in G$) share strictly fewer than $\ell$ edges: if $h_1 L \cap h_2 L$ contained a segment of length $\ell$, the translations $h_1 c h_1^{-1}$ and $h_2 c^{\pm 1} h_2^{-1}$ (choosing the sign matching orientations along the shared segment) would agree on the initial vertex of that segment, hence coincide in the free action of $G$, forcing $h_1 L = h_2 L$.

Introduce one formal integer variable $f(b)$ for each integer overlap length $b \ge k\ell$, and set $f(b) \coloneqq 0$ for $0 \le b < k\ell$. For any oriented geodesic segment $[p, q]$ in $\mathcal{T}$ ($p, q \in G$), list all translated axes $L_j = h_j L$ meeting $[p, q]$ in $b_j \ge k\ell$ edges. Because $b_j \ge k\ell \ge 4\ell > \ell$ and distinct translates overlap in $< \ell$ edges, this set of axes is finite and neither of two distinct intervals $[p,q] \cap L_j$ can contain the other; ordering them from $p$ toward $q$ orders both their entry points and their exit points strictly along $[p, q]$. Let $\varepsilon_j \in \{+1, -1\}$ record whether $[p, q]$ traverses $L_j$ along or against its positive orientation, and define
\[
  \Phi_f(p, q) \coloneqq p^{-1} \left(\prod_{j=1}^s h_j\, y^{\varepsilon_j f(b_j)}\, h_j^{-1}\right) q \in \widehat{G}.
\]
Because $\mathrm{Stab}_G(L) = \langle c\rangle$ and $y$ commutes with $c$ in $\widehat{G}$, each factor $h_j y^{\varepsilon_j f(b_j)} h_j^{-1}$ depends only on the coset $h_j \langle c\rangle$ (i.e., on the oriented axis $L_j$). Left translation by $g \in G$ sends $[p,q] \mapsto [g p, g q]$ and $h_j \mapsto g h_j$ with identical overlap lengths $b_j$ and signs $\varepsilon_j$, so $\Phi_f(g p, g q) = \Phi_f(p, q)$; reversing $[p,q]$ to $[q,p]$ reverses the list order and negates every $\varepsilon_j$, so $\Phi_f(q, p) = \Phi_f(p, q)^{-1}$. On the given solution $z \mapsto \bar{z} \in G$ of $\Sigma$, assign to each variable $z$ the lifted value $\widetilde{z} \coloneqq \Phi_f(1, \bar{z})$ (so $\widetilde{z}^{-1} = \Phi_f(1, \bar{z})^{-1} = \Phi_f(\bar{z}, 1) = \Phi_f(1, \bar{z}^{-1})$, handling inverse and repeated variable occurrences consistently). Constants have length $< k\ell$, so their segments contain no overlap of length $\ge k\ell$ and satisfy $\Phi_f(1, \bar{c}) = \bar{c}$.

Consider one signed product equation $\bar{u}_1 \bar{u}_2 = \bar{u}_3$ (where $\bar{u}_r$ are the oriented values of $u_\nu^{\epsilon_{\nu,1}}, v_\nu^{\epsilon_{\nu,2}}, w_\nu^{\epsilon_{\nu,3}}$), forming the closed oriented geodesic triangle with vertices $P_1 = 1$, $P_2 = \bar{u}_1$, $P_3 = \bar{u}_1 \bar{u}_2 = \bar{u}_3$ and tripod center $O \in \mathcal{T}$. We want $\Phi_f(P_1, P_2)\Phi_f(P_2, P_3)\Phi_f(P_3, P_1) = 1$ in $\widehat{G}$; the outer vertex labels $P_1^{-1}, P_2, P_2^{-1}, P_3, P_3^{-1}, P_1$ telescope immediately, leaving the cyclic product of the internal $h_j y^{\pm f(b_j)} h_j^{-1}$ factors around the three oriented sides $(P_1, P_2)$, $(P_2, P_3)$, $(P_3, P_1)$.
\begin{itemize}
  \item Any retained axis $L_*$ that misses the tripod center $O$ meets one tripod leg $[P_r, O]$ in the \emph{exact same} interval of length $b \ge k\ell$ on the two sides adjacent to $P_r$, traversed with opposite orientations. Moreover, on each side, all retained intervals missing $O$ lie closer to the endpoints than any retained interval passing through $O$ (as no retained interval contains another). Thus around each vertex $P_r$ ($r = 1, 2, 3$), the non-central factors cancel pairwise in exact reverse order (cyclically at $P_1$) without imposing any equation on $f$ or commuting factors from distinct axes.
  \item Call a leg long for an axis through $O$ if their common initial segment from $O$ has at least $k\ell/2$ edges. Every central axis retained on a side is long on at least one of that side's two legs. Distinct axes overlap in fewer than $\ell$ edges, so each leg is long for at most one axis. There are at most three such axes. On a side from $P_a$ to $P_b$ the possible distinct retained central axes occur in the order of the legs $a,b$. Indeed, the axis long on leg $a$ reaches farther toward $P_a$ than a different axis long on leg $b$, which can overlap its segment on leg $a$ in fewer than $\ell$ edges. If an axis is long on both legs, count it only once on the side. For each retained central axis let $p,q$ be its overlaps with the two legs it follows, using zeros when necessary. A line can follow at most two positive legs at $O$. Its three side lengths are $p+q,p,q$, with $p+q\ge k\ell$. The combined traversal has opposite sign to the separate traversals. Impose
  \begin{equation}\label{eq:tripod-hom}
    f(p + q) - f(p) - f(q) = 0
  \end{equation}
  with $f(s)=0$ for $s<k\ell$. When no axis is long on two legs, all retained occurrences of a given axis lie on the two sides incident to its long leg. A side away from that leg has overlap less than $k\ell/2$. Thus its factors are cyclic neighbors at that leg after the preceding cancellations. Equation~\eqref{eq:tripod-hom} cancels the pair, or kills the sole retained occurrence when both $p,q<k\ell$. When one axis is long on two legs, first cancel the possible factors for the third leg by the same argument. The remaining factors are powers of a single conjugate of $y$ whose total exponent vanishes by~\eqref{eq:tripod-hom}. This also covers a zero-length leg. No interchange of factors from different axes is needed.
\end{itemize}

Use only the finitely many retained lengths on the sides and the distinguished length $|m|\ell$ as unknowns, extending by zero elsewhere. Across all $\tau$ triangles we obtain a homogeneous integer linear system $A_{\Sigma} f = 0$ of at most $3\tau$ equations~\eqref{eq:tripod-hom}, each having $\ell^1$-norm $\sum_b |A_{i,b}| \le 3$. Since $|m| > k - 1$ is an integer, $|m| \ge k$, so on $[1, c^m]$ the axis $L$ itself has overlap length $b_* \coloneqq |m|\ell \ge k\ell$ (and no other translate of $L$ can share $\ge k\ell > \ell$ edges with $[1, c^m] \subseteq L$). Evaluate $A_\Sigma$ on the approximate vector $f_0(b) \coloneqq \lfloor b/\ell\rfloor$ ($b \ge k\ell$). For every row~\eqref{eq:tripod-hom} with $p + q \ge k\ell$, write $p = q_1\ell + r_1$ and $q = q_2\ell + r_2$ ($0 \le r_1, r_2 < \ell$); then $\lfloor(p+q)/\ell\rfloor \le q_1 + q_2 + 1$, while $f_0(p)$ omits at most $q_1 \le k - 1$ when $p < k\ell$ and $f_0(q)$ omits at most $q_2 \le k - 1$ when $q < k\ell$. Thus every row residual satisfies
\[
  0 \le f_0(p + q) - f_0(p) - f_0(q) \le 1 + 2(k - 1) = 2k - 1,
\]
whereas $f_0(b_*) = \lfloor |m|\ell/\ell\rfloor = |m|$. Suppose for contradiction that $A_\Sigma f = 0$ forced $f(b_*) = 0$ over $\Q$. Then $\tau \ge 1$ (zero rows cannot force $f(b_*) = 0$), and the coordinate functional $e_{b_*}\tr$ lies in the rational row span of $A_\Sigma$; choose $1 \le r \le 3\tau$ linearly independent rows of $A_\Sigma$ spanning $e_{b_*}\tr$ and an invertible $r \times r$ minor $B$ containing column $b_*$. By Cramer's rule, the rational coefficients $\lambda_1,\dots,\lambda_r$ expressing $e_{b_*}\tr$ on those $r$ columns have denominator $|\det B| \ge 1$ (as $B$ is a nonsingular integer matrix) and numerators given by $(r-1)$-row subdeterminants after replacing one row by a unit row, each bounded in absolute value by the product of the $\ell^1$-norms of the remaining $r - 1$ rows, namely $3^{r-1}$. Evaluating $e_{b_*}\tr f_0 = \sum_{i=1}^r \lambda_i (A_\Sigma f_0)_{u_i}$ therefore yields
\[
  |m| = f_0(b_*) \le r \cdot 3^{r-1} (2k - 1) \le 3\tau \cdot 3^{3\tau - 1}(2k - 1) \le 3\tau(2k - 1)\,27^\tau,
\]
contradicting~\eqref{eq:lift-threshold}. Hence $\ker_{\Q}(A_\Sigma)$ contains a vector nonzero at $b_*$; clearing denominators and choosing the overall sign so that $M \coloneqq \sgn(m) f(b_*) > 0$ gives an integer solution $f$ of $A_\Sigma f = 0$ under which $\widetilde{X} = \Phi_f(1, c^m) = y^{\sgn(m) f(b_*)} c^m = y^M c^m = c^m y^M$.
\end{proof}

\begin{remark}[Boundary checks for the lift]\label{rem:lift-pitfalls}
The following examples test the hypotheses and the residual estimate of Lemma~\ref{lem:exponent-lift}. They do not assert optimality of its threshold.
\begin{enumerate}
  \item \emph{Zero triangles ($\tau = 0$):} At $\tau = 0$, $k = 4$, and $c = a$ ($\ell = 1$), the constant assignment $X = a$ (length $1 < 4$) satisfies $m = 1 > 0 = 21 \cdot 0 \cdot 27^0$, yet fixes $X = a$ in $\widehat{G}$ ($y$-exponent $0$); the term $k - 1$ in~\eqref{eq:lift-threshold} rules out $|m| < k$.
  \item \emph{Cyclic reduction of $c$ before testing constant lengths:} Take $G = F(a,b)$ and the freely reduced but non-cyclically-reduced conjugate $c_{\mathrm{raw}} = b^{100} a b^{-100}$ of length $201$. At $\tau = 1$ and $k = 4$, fix constants $z_1 = c_{\mathrm{raw}}^{570} = b^{100} a^{570} b^{-100}$ (reduced length $770 < 4 \cdot 201 = 804$) and $z_2 = 1$, with equation $z_1 z_2 = X$. Here $m = 570 > 567 = 21 \cdot 27$, yet $z_1, z_2 \in G$ fix $X = z_1$ with zero $y$-exponent in $\langle G, y \mid [y, c_{\mathrm{raw}}] = 1\rangle$. Conjugating by $b^{-100}$ first reduces $c_{\mathrm{raw}}$ to $a$ ($\ell = 1$), exposing that the transported constant $a^{570}$ has length $570 \not< 4$.
  \item \emph{Residual bound $2k - 1$:} Replacing $2k - 1$ by $k + 3$ in the residual estimate fails already at $k = 6$: on $a^5 \cdot a^5 = a^{10}$ with $c = a$ ($\ell = 1$), both legs have length $5 < 6$, so $f_0(10) - f_0(5) - f_0(5) = 10 - 0 - 0 = 10 > 9 = k + 3$. For period $\ell = 4$ (e.g., $c = a_1^2 a_2^2$), two legs of $4k - 1$ edges meeting along $L$ give $p + q = 8k - 2$, attaining the exact maximum $\lfloor(8k-2)/4\rfloor - 0 - 0 = 2k - 1$ ($7$ at $k = 4$ and $11$ at $k = 6$).
  \item \emph{The lift can require a multiple.} For $h^2=X$ at $\tau=1$, $k=4$, take $h=c^{284}$, $X=c^{568}$, so $568>567$. Projection to the $y$-exponent after lifting gives $M=2\exp_y(\widetilde h)$. Every positive even $M=2r$ works by taking $\widetilde h=c^{284}y^r$. In particular $M=1$ is impossible. Proposition~\ref{prop:free-param-lower} will use the overgroup clause of Theorem~\ref{thm:marked-criterion} to accommodate this.
\end{enumerate}
\end{remark}

\subsection{Word support, table budget, and explicit positive binary markers}\label{subsec:markers}

We first check that $c_n$ and $K_n = [X_n, c_n]$ satisfy the non-power and full free-factor support requirements of Lemma~\ref{lem:exponent-lift} and Theorem~\ref{thm:marked-criterion}.

\begin{lemma}[Non-power and free-factor support of $K_n$]\label{lem:word-support}
For every $n \ge 2$, both $c_n(X_1,\dots,X_{n-1})$ and $K_n = [X_n, c_n]$ in~\eqref{eq:cn-kn-def} are cyclically reduced non-powers, and $K_n$ belongs to no proper free factor of $F(X_1,\dots,X_n)$.
\end{lemma}

\begin{proof}
For $n = 2$, $c_2 = X_1$ is a basis letter; for $n \ge 3$, $c_n = X_1^2 \cdots X_{n-1}^2$ is positive (hence cyclically reduced) and contains the cyclic adjacent letter pair $X_1 X_2$ only once (at the boundary of $X_1^2$ and $X_2^2$, since $n - 1 \ge 2$ gives $X_{n-1} X_1 \ne X_1 X_2$), whereas a $q$-th power ($q \ge 2$) of a positive word of length $\ge 2$ has each cyclic adjacent pair count divisible by $q$ (and $X_i^q \ne c_n$). Likewise $K_n=X_n c_n X_n^{-1}c_n^{-1}$ is cyclically reduced and contains exactly one positive occurrence of $X_n$. A cyclically reduced word that is a $q$-th power for $q\ge2$ is a concatenation of $q$ copies of its cyclically reduced root. The number of positive occurrences would be divisible by $q$.

To see that $K_n$ lies in no proper free factor of $F(X_1,\dots,X_n)$, map $F(X_1,\dots,X_n)$ into the units of the truncated noncommutative polynomial algebra $\mathcal{A} \coloneqq \F_2\langle E_1,\dots,E_n\rangle / (E_1,\dots,E_n)^4$ by $\Theta(X_i) = 1 + E_i$ (with inverse $1 + E_i + E_i^2 + E_i^3$). For $n = 2$, $\Theta(c_2) = 1 + E_1$ has leading positive-degree homogeneous component $D = E_1$ (degree~$1$). For $n \ge 3$, $(1 + E_i)^2 = 1 + E_i^2$ over $\F_2$, so $\Theta(c_n) = \prod_{i=1}^{n-1}(1 + E_i^2) = 1 + \sum_{i=1}^{n-1} E_i^2 + O(E^4)$ has leading positive-degree homogeneous component $D = \sum_{i=1}^{n-1} E_i^2$ (degree~$2$). In both cases, expanding $[1 + E_n, 1 + D + \cdots]$ modulo $(E)^4$ over $\F_2$ gives the first nonzero positive-degree homogeneous component of $\Theta(K_n) - 1$ (in degree $d_* = 2$ for $n = 2$, and $d_* = 3$ for $n \ge 3$) as
\[
  \Lambda(K_n) = E_n D + D E_n \in V^{\otimes d_*}, \qquad V = \bigoplus_{i=1}^n \F_2 E_i.
\]
Contracting all tensor slots after the first against dual functionals on $V^{\otimes (d_*-1)}$ produces $E_n$ (from $E_n D$, since $D \ne 0$) and $E_1,\dots,E_{n-1}$ (from $E_1 E_2$ when $n = 2$, and from $E_i \otimes (E_i E_n)$ in $D E_n = \sum_{i=1}^{n-1} E_i \otimes E_i \otimes E_n$ when $n \ge 3$), spanning all of $V$. If $K_n$ belonged to a proper free factor of $F(X_1,\dots,X_n)$, extending a basis of that factor to a basis $Y_1,\dots,Y_n$ of $F(X_1,\dots,X_n)$ would express $K_n$ in $Y_1,\dots,Y_r$ ($r < n$). Because $Y_j \mapsto \Theta(Y_j) = 1 + L_j + O(E^2)$ has invertible degree-one linear part $(L_1,\dots,L_n)$ in $\GL(V)$ (its matrix is the mod-$2$ abelianization of the basis change), the first nonzero homogeneous component of $\Theta(K_n) - 1$ would lie in $U_0^{\otimes d_*}$ where $U_0 = \mathrm{span}_{\F_2}(L_1,\dots,L_r) \subsetneq V$, so its first-slot contractions would lie in $U_0 \subsetneq V$, a contradiction.
\end{proof}

\begin{proposition}[Path table budget and free-parameter bound]\label{prop:free-param-lower}
Fix $n \ge 2$ and let $G = F_n * F(x_1,\dots,x_{n-1}, t)$ be the free product of $F_n = F(a_1,\dots,a_n)$ with $n$ independent free letters $x_1,\dots,x_{n-1}, t$.
\begin{enumerate}
  \item For each $N\ge0$ there are finitely many patterns $\pi$ depending only on $n,N$, with associated tables $\Sigma_\pi$ of at most
  \begin{equation}\label{eq:triangle-budget}
    T \coloneqq 3N + 6n + |K_n| + 1
  \end{equation}
  signed product equations. For any group $\Gamma$ choose $U=(a_1,\ldots,a_n)\in\Gamma^n$, coefficients $(x_1,\ldots,x_{n-1},\xi)\in\Gamma^n$ satisfying $K_n(x)=1$ with $x_n=\xi$, and $t\in\Gamma$. Form $V$ by~\eqref{eq:balanced-family}. With parameters $a_1,\ldots,a_n,x_1,\ldots,x_{n-1},t$ interpreted by these elements,
  \[
    \delta_\Gamma(U,V)\le N
    \iff \text{some $\Sigma_\pi$ has a solution with $X=\xi$.}
  \]
  Here $X$ is a distinguished input variable. Its value is specified in the solution under consideration. The tables contain neither a constant assignment for $X$ nor an equation defining it as a power. Only the other parameters occur as constants.
  \item In $G = F_n * F(x_1,\dots,x_{n-1}, t)$, for every nonzero integer $m \in \Z$, setting $X = c_n(x_1,\dots,x_{n-1})^m$ gives an ordinary product cost $p = \delta_G(U, P_n(x,t))$ satisfying
  \begin{equation}\label{eq:free-param-bound}
    |m| \le 21\bigl(3p + 6n + |K_n| + 1\bigr)\,27^{3p + 6n + |K_n| + 1}.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Represent each live row $R_i$ along an ordinary path in $\Gamma^n$ in framed form $R_i = d_i r_i^{e_i} d_i^{-1}$ with $d_i \in \Gamma$, $r_i \in \Gamma$, and $e_i \in \{\pm 1\}$, initialized at $d_i = 1, r_i = a_i, e_i = +1$. Free inversions flip $e_i \mapsto -e_i$ and free conjugations by $g \in \Gamma$ update $d_i \mapsto g d_i$ without using any equations. At a charged right multiplication $R_i \leftarrow R_i R_j$ ($i \ne j$), freeze $(d_i, e_i)$ and update the stored core $r_i$ to $r'_i \coloneqq r_i (h r_j^{e_i e_j} h^{-1})$, where
\[
  h = d_i^{-1} d_j \quad \text{if } e_i = +1,
  \qquad
  h = r_i^{-1} d_i^{-1} d_j \quad \text{if } e_i = -1.
\]
Indeed, when $e_i = +1$, $d_i r'_i d_i^{-1} = (d_i r_i d_i^{-1})(d_j r_j^{e_j} d_j^{-1}) = R_i R_j$; when $e_i = -1$,
\begin{align*}
  d_i (r'_i)^{-1} d_i^{-1}
  &= d_i \bigl(h r_j^{e_j} h^{-1} r_i^{-1}\bigr) d_i^{-1}
   = d_i \bigl(r_i^{-1} d_i^{-1} (d_j r_j^{e_j} d_j^{-1}) d_i\bigr) d_i^{-1}\\
  &= (d_i r_i^{-1} d_i^{-1})(d_j r_j^{e_j} d_j^{-1}) = R_i R_j.
\end{align*}
In the table $\Sigma_\pi$, $h$ is simply an unconstrained variable, and $q_1 = h r_j^{e_i e_j}$, $q_2 = q_1 h^{-1}$, $r'_i = r_i q_2$ uses $3$ signed triangles per charged product (at most $3N$ triangles, take all sequences of length $\le N$ with ordered distinct donor and recipient indices and the indicated signs). At the end of the path, restoring $V_i = d_i r_i^{e_i} d_i^{-1}$ uses $2$ triangles per row ($2n$ triangles). On the target side, forming $A_i = a_i x_i$ ($x_n = X$) uses $n$ triangles, multiplying the $|K_n|$ factors of $K_n(A)$ uses $|K_n| - 1$ triangles, forming $g = (t K_n(A)^{-1}) t^{-1}$ uses $2$ triangles, and forming $V_i = ((g A_i) g^{-1}) x_i^{-1}$ uses $3n$ triangles while sharing the output variable $V_i$ with the path endpoint. The total triangle count is at most $3N + 2n + n + (|K_n| - 1) + 2 + 3n = 3N + 6n + |K_n| + 1 = T$. The witness values of $h$ above show how to encode any path. Conversely, implement each update of the stored cores directly by Lemma~\ref{lem:derived-moves}(1), taking its sign and conjugator from the table. Apply the final frames at zero cost. A solution at $X=\xi$ thus reaches exactly the desired $V$. Allowing a different value for $X$ would in general produce a different endpoint.

(2) The construction after Lemma~\ref{lem:all-solutions-trivial} gives $p=\delta_G(U,P_n(x,t))<\infty$ at $X = c_n(x_1,\dots,x_{n-1})^m$ ($m \ne 0$). Assume for contradiction that $|m| > 21 T_p 27^{T_p}$ where $T_p = 3p + 6n + |K_n| + 1 \ge 17$. By~(1), some pattern system $\Sigma_\pi$ of $\tau \le T_p$ signed triangles has a solution in $G$ with $X = c_n^m$, where every constant in $\Sigma_\pi$ has length $1 < 4|c_n|$. By Lemma~\ref{lem:word-support}, $c_n$ is cyclically reduced and not a proper power in $G$, and $|m| > 21 T_p 27^{T_p} \ge \max\{3, 21\tau 27^\tau\}$. Applying Lemma~\ref{lem:exponent-lift} with $k = 4$ yields a solution of $\Sigma_\pi$ in
\begin{align*}
  \widehat{G} &= \langle G, y \mid [y, c_n] = 1\rangle \cong Q * \langle t\rangle * F(a_1,\dots,a_n),\\
  Q &\coloneqq \bigl\langle x_1,\dots,x_{n-1}, y \bigm| [y, c_n(x_1,\dots,x_{n-1})] = 1\bigr\rangle,
\end{align*}
fixing $a_1,\dots,a_n, x_1,\dots,x_{n-1}, t$ and giving $X$ the value $\tilde{x}_n \coloneqq c_n^m y^M$ for some integer $M > 0$. By~(1) applied in $\Gamma = \widehat{G}$, this lifted table solution yields an ordinary path of cost $\le p$ in $\widehat{G}$ from $U = (a_1,\dots,a_n)$ to the exchange tuple $\widetilde{V}$ with marked coefficients $(\tilde{x}_1,\dots,\tilde{x}_n) = (x_1,\dots,x_{n-1}, c_n^m y^M) \in Q^n$.

Let $H_n = F(X_1,\dots,X_n)/\ncl{K_n}$ and $B_0 = F(x_1,\dots,x_{n-1})$. Renaming $X_n$ as $y$ identifies $Q$ with $H_n$ itself; since $K_n$ is nontrivial and not a proper power (Lemma~\ref{lem:word-support}), $Q$ is a torsion-free one-relator group, so $\F_2[Q]$ has no zero divisors~\cite{LewinLewin1978,LNB2025}. Moreover, both $H_n$ and $Q$ decompose as free products with amalgamation over $\langle c_n\rangle \cong \Z$:
\[
  Q \cong B_0 *_{\langle c_n\rangle} \bigl(\langle c_n\rangle \times \langle y\rangle\bigr),
  \qquad
  H_n \cong B_0 *_{\langle c_n\rangle} \bigl(\langle c_n\rangle \times \langle X_n\rangle\bigr).
\]
Consider the homomorphism $\iota \colon H_n \to Q$ fixing $B_0$ pointwise and sending $X_n \mapsto c_n^m y^M$. On the abelian second factor $\langle c_n\rangle \times \langle X_n\rangle \cong \Z^2$, $\iota$ acts by $(r, s) \mapsto (r + m s, M s)$, which is injective because $M > 0$, and satisfies $\iota(c_n^r X_n^s) \in \langle c_n\rangle \iff M s = 0 \iff s = 0$, so $\iota^{-1}(\langle c_n\rangle) = \langle c_n\rangle$. Consequently $\iota$ carries every reduced alternating amalgam word in $H_n$ to a reduced alternating amalgam word in $Q$, proving that $\iota \colon H_n \hookrightarrow Q$ is injective. For $M>1$ there is no left inverse $r\colon Q\to H_n$. Otherwise $c_n^m r(y)^M=X_n$ would force $M\exp_{X_n}(r(y))=1$. By Lemma~\ref{lem:word-support}, $K_n$ lies in no proper free factor, so Theorem~\ref{thm:marked-criterion}(3) gives $\delta_{\widehat G}(U,\widetilde V)=\infty$, a contradiction.
\end{proof}

Finally, we transfer the free-parameter lower bound into $F_n = F(a_1,\dots,a_n)$ itself using explicit positive binary-marker chains built from $a_1$ and $a_2$, avoiding any implicit-function theorem.

\begin{proposition}[Positive binary-marker transfer]\label{prop:marker-transfer}
Fix $n \ge 2$ and $N \ge 0$. With $d_n = |c_n|$ and $T = 3N + 6n + |K_n| + 1$ as in~\eqref{eq:triangle-budget}, define
\begin{equation}\label{eq:marker-params}
  \begin{aligned}
    s &\coloneqq 10T, & m &\coloneqq 2^s, & B_* &\coloneqq T + d_n - 1 + s,\\
    J &\coloneqq 3B_* + 1, & e &\coloneqq \lceil\log_2(nJ)\rceil.
  \end{aligned}
\end{equation}
For each integer $0 \le \nu < nJ$, write $\nu$ in $e$ binary digits (with leading zeros), replace digits $0$ and $1$ by the two-letter words $a_2 a_1$ and $a_2 a_2$ respectively, prefix $a_1^2 a_2$, and append $a_2$ to obtain a positive block $W_\nu \in F(a_1, a_2) \le F_n$ of length $4 + 2e$. Concatenate consecutive groups of $J$ blocks into $n$ positive words
\[
  w_i \coloneqq W_{(i-1)J} W_{(i-1)J + 1} \cdots W_{iJ - 1} \in F(a_1, a_2) \qquad (1 \le i \le n),
\]
set $(x_1,\dots,x_{n-1}, t) = (w_1,\dots,w_{n-1}, w_n)$, and set $x_n = c_n(x_1,\dots,x_{n-1})^m$. Then $P_{n,N} \coloneqq P_n(x,t) \in F_n^n$ satisfies $\delta_{F_n}(U, P_{n,N}) > N$, and its total freely reduced length $L_{n,N} = \sum_{i=1}^n |V_i|$ satisfies~\eqref{eq:liminf-log}.
\end{proposition}

\begin{proof}
Observe first that $m = 2^{10T} = 1024^T > 21 T \cdot 27^T$ for every integer $T \ge 1$: at $T = 1$, $1024 > 567$, and multiplying $T$ by $(T+1)/T \le 2$ multiplies the right-hand side by at most $54 < 1024$. Next verify that two distinct occurrences of signed blocks $W_\alpha^{\pm 1}, W_\beta^{\pm 1}$ at different starting positions in a freely reduced word of $F_n$ \emph{never overlap}: positive and negative blocks use disjoint alphabets $\{a_1, a_2\}$ versus $\{a_1^{-1}, a_2^{-1}\}$; every positive block has length $4 + 2e$, ends in $a_2$, and contains $a_1^2$ \emph{solely} at its initial two letters (every subsequent $a_1$ is immediately preceded and followed by $a_2$), so a positive overlap of length $\ge 2$ would place $a_1^2$ strictly inside the earlier block while a $1$-letter overlap would equate the final $a_2$ with the initial $a_1$; and taking inverses rules out overlaps among negative blocks. Distinct indices $0 \le \alpha \ne \beta < nJ$ give distinct blocks $W_\alpha \ne W_\beta$ of equal length.

Suppose for contradiction that $\delta_{F_n}(U, P_{n,N}) \le N$. By Proposition~\ref{prop:free-param-lower}(1), some table $\Sigma_\pi$ of $\tau \le T$ signed triangles with single-letter constants $a_1,\dots,a_n$ and slots for $x_1,\dots,x_{n-1}, t, X$ holds in $F_n$ (for this transfer regard the parameter slots other than the $a_i$ as variables) at $x_i = w_i$ ($i < n$), $t = w_n$, and $X = c_n(w_1,\dots,w_{n-1})^{2^s}$. Temporarily adjoin to $\Sigma_\pi$ exactly $d_n - 1$ products multiplying the letters of $c_n(w_1,\dots,w_{n-1})$ in distinct intermediate slots (zero products when $d_n = 1$) followed by $s$ repeated squarings $u_{r+1} = u_r u_r$ ending at the slot $X$; this enlarged table $\Sigma^+$ has $\tau + d_n - 1 + s \le B_*$ products in $F_n$.

Write each listed reduced product $\bar{u}\bar{v} = \bar{z}$ in $\Sigma^+$ via maximal middle cancellation as $\bar{u} = p_\nu r_\nu$, $\bar{v} = r_\nu^{-1} q_\nu$, $\bar{z} = p_\nu q_\nu$. Each of the three join points $(p_\nu \mid r_\nu)$, $(r_\nu^{-1} \mid q_\nu)$, $(p_\nu \mid q_\nu)$ lies strictly inside at most one occurrence of a signed block $W_\alpha^{\pm 1}$ (by non-overlap). Across all $\le B_*$ products in $\Sigma^+$, at most $3B_*$ block indices $\alpha \in \{0,\dots,nJ-1\}$ are ever cut internally on either orientation. (In fact, at most $2B_*$ indices can be cut, because three simultaneous internal cuts require $p_\nu, r_\nu, q_\nu$ nonempty and equate the sign of the last letter of $p_\nu$ with both the first letter of $r_\nu$ and the first letter of $q_\nu$, whereas the middle cut equates the inverse of the first letter of $r_\nu$ with the first letter of $q_\nu$.) Since $J = 3B_* + 1 > 3B_*$, each of the $n$ chains $w_i$ ($1 \le i \le n$) contains at least one block index $\alpha_i \in [(i-1)J, iJ - 1]$ that is never cut internally anywhere in $\Sigma^+$.

Introduce fresh free letters $Z_1,\dots,Z_n$ and define $\Upsilon \colon F_n \to F_n * F(Z_1,\dots,Z_n)$ by replacing every occurrence of $W_{\alpha_i}$ and $W_{\alpha_i}^{-1}$ in any freely reduced word $w \in F_n$ simultaneously by $Z_i$ and $Z_i^{-1}$ (followed by free reduction if any arises). By non-overlap and disjointness of $W_{\alpha_i}^{\pm 1}$ from single basis letters, $\Upsilon(a_j) = a_j$, $\Upsilon(w^{-1}) = \Upsilon(w)^{-1}$, and on every product $(p_\nu r_\nu)(r_\nu^{-1} q_\nu) = p_\nu q_\nu$ in $\Sigma^+$, uncutness of $W_{\alpha_1},\dots,W_{\alpha_n}$ ensures $\Upsilon(p_\nu r_\nu) = \Upsilon(p_\nu)\Upsilon(r_\nu)$, $\Upsilon(r_\nu^{-1} q_\nu) = \Upsilon(r_\nu)^{-1}\Upsilon(q_\nu)$, and $\Upsilon(p_\nu q_\nu) = \Upsilon(p_\nu)\Upsilon(q_\nu)$, so $\Upsilon$ preserves every product equation in $\Sigma^+$. Moreover, because the chosen block $W_{\alpha_i}$ occurs once in $w_i$ and in no other chain, $\Upsilon(w_i) = p'_i Z_i q'_i$ with untouched flanks $p'_i, q'_i \in F(a_1, a_2)$. Compose $\Upsilon$ with the group homomorphism $\Theta_0 \colon F_n * F(Z_1,\dots,Z_n) \to F_n * F(z_1,\dots,z_n)$ fixing $F_n$ and sending $Z_i \mapsto (p'_i)^{-1} z_i (q'_i)^{-1}$ for independent fresh generators $z_1,\dots,z_n$. Then $\Psi_0 \coloneqq \Theta_0 \circ \Upsilon$ fixes $a_1,\dots,a_n$, sends $\Psi_0(w_i) = z_i$ for all $1 \le i \le n$, preserves every product in $\Sigma^+$, and therefore sends the slot $X$ (by the $d_n - 1 + s$ power-building equations in $\Sigma^+$, and indeed directly because $c_n(w_1,\dots,w_{n-1})^m$ is a positive concatenation of whole chains $w_i$ across whose boundaries no block can straddle) to $\Psi_0(X) = c_n(z_1,\dots,z_{n-1})^m$.

Now \emph{discard the $d_n - 1 + s$ temporary power-building equations}, retaining the witnessed values in $G = F_n * F(z_1,\dots,z_n)$ on the original $\tau \le T$ signed triangles of $\Sigma_\pi$ alone. (Discarding the temporary equations before lifting is essential: keeping them would lock $X = c_n^m$ in the centralizer extension and inflate the triangle count to $B_*$, where $2^{10T} \le 21 B_* 27^{B_*}$.) By Proposition~\ref{prop:free-param-lower}(1), those $\tau \le T$ triangles witness $\delta_G(U,\allowbreak P_n((z_1,\allowbreak\dots,\allowbreak z_{n-1},\allowbreak c_n(z)^m), z_n)) \le N$, whence Proposition~\ref{prop:free-param-lower}(2) gives $m \le 21 T 27^T$, contradicting $m = 2^{10T} > 21 T 27^T$. Thus $\delta_{F_n}(U, P_{n,N}) > N$.

Finally, we bound the total freely reduced length $L_{n,N} = \sum_{i=1}^n |V_i|$ from above. Each chain $w_i$ ($1 \le i \le n$) has length $h \coloneqq (4 + 2e)J$, so $|x_i| = h$ for $i < n$, $|t| = h$, $|x_n| \le m d_n h$, $|A_i| \le 1 + |x_i|$, and direct concatenation (which free reduction can only shorten) yields
\begin{equation}\label{eq:length-bound}
  \begin{aligned}
    |g| &\le 2h + 2\bigl(1 + m d_n h + d_n(1 + h)\bigr),\\
    L_{n,N} &\le 2n|g| + n + 2(n - 1 + m d_n)h.
  \end{aligned}
\end{equation}
For fixed $n \ge 2$, as $N \to \infty$ we have $T = 3N + O_n(1)$, $s = 30N + O_n(1)$, $J = O_n(N + 1)$, $e = O_n(\log(N + 2))$, and $h = O_n((N+1)\log(N+2))$, so~\eqref{eq:length-bound} gives $2 + L_{n,N} \le 2^{30N + O_n(\log(N+2))}$, i.e.,
\[
  \log_2(2 + L_{n,N}) \le 30N + O_n\bigl(\log(N + 2)\bigr).
\]
Because every $P_{n,N}$ has finite ordinary cost by Lemma~\ref{lem:all-solutions-trivial}(1) while $\delta_{F_n}(U, P_{n,N}) > N \to \infty$, and only finitely many $n$-tuples in $F_n^n$ have total reduced length below any fixed bound, we have $L_{n,N} \to \infty$. Dividing $\delta_{F_n}(U, P_{n,N}) \ge N + 1$ by $\log_2(2 + L_{n,N}) \le 30N + O_n(\log(N+2))$ yields~\eqref{eq:liminf-log}. Together with Lemma~\ref{lem:all-solutions-trivial}, this completes the proof of Theorem~\ref{thm:balanced-cost}.
\end{proof}

\begin{remark}[Formal solutions versus explicit markers]\label{rem:formal-solutions}
The preceding proof needs no implicit-function theorem. For comparison, fix $m$ with $|m|>21T27^T$ and suppose that \emph{every} specialization of the other parameters in $F_n$ had cost at most $N$. Substituting $c_n(x)^m$ for $X$ makes the disjunction of the tables an unrestricted positive $\forall\exists$ sentence with constants $a_i$. The disjunctive formal-solution theorem of Andr\'e and Fruchter~\cite[Theorem~5.1, preprint pp.~36--37]{AF2022}, in the tradition of Merzlyakov~\cite{Merzlyakov1966}, applies since $F_n$ is nonabelian free with trivial finite radical. It would give one table over the free product with independent parameters. Restoring the input slot at the witnessed value permits Proposition~\ref{prop:free-param-lower}(2), a contradiction. This alternative gives no explicit markers.

An implication with premise $K_n(x)=1$ restricts the universal variables and would not justify that step. We also use no NTQ parametrization. In particular the branch maps in the revised preprint of Kharlampovich and Myasnikov~\cite[arXiv version~3, Theorem~12, pp.~160--161]{KM2005} can have quotient kernels. Even an embedding would require a separate identification of the corrected target and maps with those in Proposition~\ref{prop:free-param-lower}. We refer to the versioned preprint only for this distinction.
\end{remark}

\section{Comparison with prior work and scope boundaries}\label{sec:literature}

\subsection*{Rank-two stabilization precedents}
In the rank-three instance of Myasnikov, Myasnikov and Shpilrain~\cite[Theorem~1.6 and Proposition~5.1]{MMS2002}, put $F=F(x_1,x_2,x_3)$ and $R=\ncl{[x_1,x_2],x_3}$. The quotient $F/R$ is $\Z^2$. In $F/[R,R]$ they give infinitely many inequivalent two-element systems with the same normal closure that become stably equivalent. The rank parameter of their theorem counts ambient generators. Their proof uses stable tameness over the Laurent ring. We do not identify stabilization of a matrix with a path of prescribed cost in a group free product.

For the free ambient group $F_2$, Barmak~\cite[preprint Theorems~1 and~5]{Barmak2025} uses Evans's matrix~\cite{Evans1999}, following the Laurent-ring phenomenon of Bachmuth and Mochizuki~\cite{BM1982}. The resulting presentation of $\Z^2$ is inequivalent to $([x,y],1)$ even allowing ambient automorphisms. Fern\'andez~\cite[Example~3.4 and Appendix~A]{Fernandez2024} obtains $Q^{**}$-equivalence. This does not by itself specify a path with exactly one pair and no changes of marking. See Hog-Angeloni and Metzler~\cite{HogAngeloniMetzler1993,HogAngeloniMetzler2017} for related questions about two-complexes. We make no claim of priority.

\subsection*{Higher-rank ring and group-ring boundaries}
Theorem~\ref{thm:isolation} adapts the block and cell method of Gerasimov~\cite{Gerasimov1989}. His application gives a ring $R$ in which $\GE_n(R)$ is a proper free factor of $\GL_n(R)$ for every $n\ge2$. In the group-ring description of ordinary row moves, diagonal operations use signed group elements. One cannot silently enlarge them to arbitrary ring units. Our affine formulation in Theorem~\ref{thm:domain-cert} tracks each group move and uses a single degree-raising shift.

Here are some boundaries of the argument.
\begin{itemize}
  \item The Laurent-ring stability argument of~\cite[\S5]{MMS2002} uses Suslin's work~\cite{Suslin1977}. There is also a direct limitation of~\eqref{eq:four-dat} over a commutative domain. Passing to its fraction field, the annihilator of a nonzero column has dimension $n-1$. Clearing denominators would make that space generated by a single row if the first kernel equality held, impossible for $n\ge3$.
  \item Compare Cohn's work on elementary matrices and free ideal rings~\cite{Cohn1966,Cohn1985}. In the full-support case of Theorem~\ref{thm:marked-criterion}, the augmentation ideal of $D_H=k[H]$ is generated on the left by the $x_i-1$, by the product rule for differences. It cannot be projective. Otherwise $D_H^n\to\ker\epsilon$, $a\mapsto a\cdot v$, would split and its kernel $D_H w$ would be a summand. Since $w\ne0$ and $D_H$ is a domain, the map $d w\mapsto d$ would extend to $D_H^n$, giving a column $b$ with $w b=1$, contrary to~\eqref{eq:four-dat}.
  \item Avramidi and Delzant~\cite[Theorem~4 in the preprint]{AD2026} prove freeness of $n$-generated ideals and $\GL_n(k[Q])=\GE_n(k[Q])$ under their hypothesis $\mathcal H_n$ of an isometric action on a $\delta$-hyperbolic space with minimal displacement greater than $100\delta\log_2((n+1)!)$. The preceding ideal excludes that hypothesis for our full-support quotient $H$ at this $n$.
\end{itemize}

\subsection*{Area bounds, relative obstructions, and companion results}
Bridson~\cite[Lemma~2.7 and Proposition~2.8]{Bridson2015} bounds generator area by Fibonacci numbers under his dihedral and stabilized move conventions. Here Proposition~\ref{prop:spare-upper}(2) bounds each relative normal area by $2|K_n|+1$ ($9$ for $n=2$ and $8n-3$ for $n\ge3$) even along the sequence of Theorem~\ref{thm:balanced-cost} with unbounded ordinary product cost. Sadofschi Costa~\cite[Theorems~A and~B]{SadofschiCosta2026} gives relative counterexamples with normally generating pairs in a non-free ambient group. Inequivalence there persists for every number of added pairs, even with the allowed relative changes of generators. Our ambient pairs have proper normal closure and become equivalent with one added pair.

Two companion manuscripts by the same author address related two-row problems. These comparisons supply context only.
\begin{enumerate}
  \item \emph{Ordinary Andrews--Curtis moves, quantitative stabilization costs, and proved limitations of tests} treats an opposite-sign Fibonacci family. Its rank-two exchange uses $g=t[B,A]t^{-1}$ and trailing padding. For its indexed family the ordinary and $\Aut(F_2)$-extended product costs both equal $2m+4$, each relative normal area equals nine and one-pair cost is at most sixteen. It also proves eventual periodicity of stabilized costs. Proposition~\ref{prop:marker-transfer} uses the positive binary blocks of that work and extends the finite-product replacement to $n$ chains. Earlier formal work on stabilization costs already gives unbounded ordinary cost with a bounded one-pair cost for balanced pairs and separate examples of inequivalent two-row systems in free groups. The contribution here concerns every fixed row count with the marking held fixed.
  \item \emph{One-row exchanges with a common proper normal closure} treats a trefoil family in $F_3$, a blank-row family associated to $\mathrm{BS}(2,3)$ in $F_2$ and two-bridge matrix factorizations. Its negative examples have two rows with three-row completions. Here the surface construction varies the ambient group with the number of rows.
\end{enumerate}

\section{Verification and reproducibility}\label{sec:checks}

\subsection{Scope of Lean~4.37.1 verification and specification mutation controls}\label{subsec:formal-scope}

Table~\ref{tab:verification-tiers} summarizes the exact division between machine-checked Lean~4.37.1 declarations and paper proofs in this article.

\begin{table}[ht]
\centering
\caption{Verification tiers for the results of this article.}\label{tab:verification-tiers}
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.23\textwidth}>{\raggedright\arraybackslash}p{0.44\textwidth}@{}}
\toprule
Result in paper & Verification tier & Principal Lean~4.37.1 declarations or status \\
\midrule
Definition~\ref{def:moves} & Paths, padding, generation & \texttt{Ambient.Path}, \texttt{Ambient.pad}, \texttt{Ambient.\allowbreak NormallyGenerates} \\
Theorem~\ref{thm:formal-core} (basic) & Lean~4.37.1 theorem & \texttt{Ambient.\allowbreak one\_pair\_\allowbreak does\_not\_cancel} (\texttt{OnePair\_Stmt}) \\
Theorem~\ref{thm:formal-core} (proper) & Lean~4.37.1 theorem & \texttt{Ambient.proper} (\texttt{Proper\_Stmt}), \texttt{Ambient.misses\_t} \\
Lemma~\ref{lem:derived-moves}(5), Cor.~\ref{cor:spare-collapse} & Local lemmas and separate client & \texttt{Ambient.kills}, \texttt{Ambient.map\_path}, \texttt{Ambient.\allowbreak same\_normal\_closure}, \texttt{Checks215.spare}, \texttt{Checks215.\allowbreak proper\_pad} \\
Theorem~\ref{thm:isolation} & Lean~4.37.1 internal & \texttt{Isolation.isolation} \\
Theorem~\ref{thm:domain-cert} (existential pad) & Lean~4.37.1 internal & \texttt{Isolation.Cert.\allowbreak cancellation\_\allowbreak fails\_of\_domain} \\
Prop.~\ref{prop:spare-upper} ($2|K|+4n$ bound) & Paper proof + finite check & Existence via \texttt{Isolation.stable\_exchange}; count paper-only \\
Theorem~\ref{thm:marked-criterion} & Paper proof & Unformalized general one-relator instantiation and converse \\
Lemmas~\ref{lem:all-solutions-trivial}--\ref{lem:word-support} & Paper proof & Unformalized paper lemmas \\
Props.~\ref{prop:free-param-lower}--\ref{prop:marker-transfer}, Thm.~\ref{thm:balanced-cost} & Paper proof & Unformalized all-rank balanced cost application \\
\bottomrule
\end{tabular}
\end{table}

The distance $\delta$ is paper notation. In the Lean~4.37.1 specification, $\mathrm{Path}_C(r, k, s)$ is encoded on $\mathrm{Fin}\,n \to C$, $\pad(r)$ prepends the positive generator of \texttt{Multiplicative\allowbreak\ Int} at index~$0$ of the free product \texttt{Monoid.\allowbreak Coprod\allowbreak\ C}\allowbreak\ \texttt{(Multiplicative\allowbreak\ Int)}, and the two top-level propositions are:
\begin{itemize}
  \item \texttt{Ambient.\allowbreak OnePair\_Stmt}: for all $n \ge 2$, there exist $C$, a group structure on $C$, and $U, V \colon \mathrm{Fin}\,n \to C$ such that $C$ is torsion-free, $\exists k,\, \mathrm{Path}(\pad\,U, k, \pad\,V)$, and $\neg \exists k,\, \mathrm{Path}(U, k, V)$;
  \item \texttt{Ambient.\allowbreak Proper\_Stmt}: the same existential statement conjoined with equality of normal closures (\texttt{Subgroup.\allowbreak normalClosure} on the ranges of $U$ and $V$) and the two non-generation clauses $\neg\,\text{\texttt{Normally\allowbreak Generates}}\ U$ and $\neg\,\text{\texttt{Normally\allowbreak Generates}}\ V$.
\end{itemize}
The proof of \texttt{Ambient.proper} uses \texttt{Isolation.Cert.\allowbreak surface\_exchange} and \texttt{Isolation.Cert.tf\_C} on the semidirect product, then reindexes and transports the added free generator. The free letter $t$ detects properness. The proof of \texttt{Ambient.\allowbreak one\_pair\_does\_not\_cancel} forgets the closure clauses of this result. The internal domain theorem gives reachability after padding and non-reachability before padding, with no numerical product bound. Its proof uses a concrete operator algebra. The identification with the abstract free product in Lemma~\ref{lem:dual-free-product} is part of the paper argument.

The recorded Lean~4.37.1 build and local statement comparison passed for the two selected targets. The solution export contains $19{,}604$ declarations and only the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The local checks record acceptance by \texttt{con-ron} ($19{,}604$ declarations), a successful advisory NanoDa run and \texttt{lean4lean} replay ($19{,}601$ non-axiom declarations). A separate client proves the historical path equivalence at each $k$ and equality of the padding definitions. Another client importing the specification independently of the proofs establishes the spare-row and padded-properness statements. No hosted verification is claimed.

Across the original tests and a separate audit, sixteen mutations were checked against the original standalone sanity client. It rejected fourteen, including a substitution of the tautology $\ncl{U}_C=\ncl{U}_C$ for equality of the closures. Two mutations of the multiplication constructor escaped.
\begin{enumerate}
  \item replacing the cost increment $k + 1$ by $k + k + 1$ (making two products cost~$3$ instead of~$2$); and
  \item replacing the product $s_i s_j$ by $s_i r_j$, so that a modified donor row contributes its stale initial value $r_j$ rather than its current value $s_j$ (for example, starting from $(1, a)$ in an infinite cyclic group, inverting slot~$2$, and multiplying slot~$1$ by slot~$2$ yields $(a^{-1}, a^{-1})$ legitimately versus $(a, a^{-1})$ under the stale-donor mutation).
\end{enumerate}
The original positive multiplication test followed reflexivity, so $k=0$ and $s=r$. The historical cost-equivalence test rejected both changes. The sealed specification has the correct increment and operands. A proposed guard \texttt{extend\_product} takes an arbitrary prefix $\mathrm{Path}_C(r,k,s)$ and $i\ne j$ and checks the resulting path to $s[i\coloneqq s_i s_j]$ at cost $k+1$. The extended client rejected all sixteen mutations in an isolated direct Lean probe. The proposal adds this guard and the three cases of tautological closure, altered increment and stale donor to the original thirteen. It is separate from the formal package whose multi-kernel results are reported above.

\subsection{Deterministic finite computational controls}\label{subsec:finite-controls}

To corroborate the algebraic formulas, sign conventions, and boundary examples across Sections~\ref{sec:exchange}--\ref{sec:balanced}, deterministic Python~3 checks (using exact integer tuples for reduced free-group words and exact rational linear algebra over $\Q$) verify the following finite instances:
\begin{enumerate}
  \item \emph{Four-stage spare-row paths, Nielsen transport, and tensor support:} Exact literal move replay confirms the $2|K_n| + 4n$ product count ($16$ at $n = 2$, $12n - 4$ for $3 \le n \le 6$) across $45$ test tuples covering genuine new free generators, blank spares, and internal word spares for $m \in \{-2, 0, 2\}$, $100$ random simultaneous Nielsen product/inversion identities (Lemma~\ref{lem:nielsen-transport}), the $x_1 = x_2 = 1$ zero-cost unmarked degeneration (Example~\ref{ex:unmarked-counterexample}), the non-power solution $c_3(a_1, a_1^{-1}) = 1$ with $x_3 = a_3 \ne 1$, and full rank-$n$ first-slot $\F_2$ tensor support invariance (Lemma~\ref{lem:word-support}) for both $K_n$ and $K_{\mathrm{surf}}$ across $2 \le n \le 9$ under random Nielsen basis substitutions (contrasted with rank drop to~$2$ for an embedded two-letter commutator $[X_1, X_2]$ when $n \ge 3$).
  \item \emph{Degree-zero control.} Over $\F_2[r,s]$ the checks evaluate $wv=0$, the constant terms of $w$ and $e_2$, the pairing $e_2e_1\tr=0$ and the inequality $\Id_2\ne\Id_2+E_{12}$. The argument for the whole orbit and the singleton cells is in Remark~\ref{rem:transvection-control}.
  \item \emph{Ordinary power-subfamily paths, framed tables, and binary markers:} Forward and reverse literal move replay verifies the $2|m|d_n + 4(n-1)$ upper bound of Lemma~\ref{lem:all-solutions-trivial}(2) across $2 \le n \le 6$ and $m \in \{-4,-1,0,1,4\}$ (as well as $574$ word pairs from a local benchmark using the SAIR Andrews--Curtis challenge~\cite{SAIR2026} and six controls, used only as parameters $(x_1,t)$), $1{,}200$ signed framed-row multiplications across all four sign pairs $(e_i, e_j) \in \{\pm 1\}^2$ (rejecting the unshifted inverted-recipient formula), and positive binary-marker non-overlap, the $\le 2$ internal-cut bound per triangle (including $27$ saturated adjacent-block tests showing $J = 2b$ can cut every block while $J = 2b + 1$ and $J = 3b + 1$ always preserve an uncut block), small-exponent target transfers, and exact parameter inequalities $2^{10T} > 21 T 27^T$ without expanding $2^{10T}$-power words.
  \item \emph{Shared-length tripod lifts and boundary controls:} Exact Cayley-tree axis extraction and rational nullspace basis scaling confirm noncommutative tripod cancellation $\Phi_f(P_1,P_2)\Phi_f(P_2,P_3)\Phi_f(P_3,P_1) = 1$ without commuting distinct axes across $425$ oriented triangles ($2{,}137$ axis runs and $737$ integer kernel basis vectors), including eight one-triangle square lifts $h^2 = X$ at $|m| = 568$ giving $|M|=2$ for the chosen primitive vectors, a three-leg configuration on $c = a_1 a_2 a_1 a_2 a_3 a_2$ producing three nonzero central equations, and attainment of the exact residual maxima $2k - 1 \in \{7, 11\}$ at $k \in \{4, 6\}$ alongside the $\tau = 0$ and non-cyclically-reduced $c_{\mathrm{raw}}^{570}$ counterexample parameters of Remark~\ref{rem:lift-pitfalls}.
\end{enumerate}

\bibliographystyle{amsplain}
\bibliography{references}
\end{document}